\documentclass[11pt]{amsart}

\usepackage{amssymb}
\usepackage{booktabs}
\usepackage{url}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hidelinks]{hyperref}

\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem*{maintheorem}{Main Theorem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{certificate}[theorem]{Certified fact}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\Sph}{S^2}
\newcommand{\OO}{\mathrm{O}(3)}
\newcommand{\Sym}{\mathfrak{S}}
\newcommand{\Pstar}{P^{*}}
\newcommand{\Estar}{E^{*}}
\newcommand{\Ecap}{\widetilde{E}}
\newcommand{\tone}{t_1}
\newcommand{\Conf}{\mathcal{M}}
\newcommand{\Orb}{\operatorname{Orb}}
\newcommand{\Gt}{G_\tau}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\interior}{\operatorname{int}}
\newcommand{\Dom}{\operatorname{Dom}}
\newcommand{\Kern}{\operatorname{Kern}}

\newcommand{\Tq}{T_q}
\newcommand{\zenodoDOI}{10.5281/zenodo.25115665}

\begin{document}

\title[Coulomb energy minimizers for thirteen points]{Optimality and uniqueness of Coulomb energy minimizers for thirteen points on the sphere}

\author{Katherine Xie}
\address{University of California, Irvine, CA, USA}
\email{kathex5@uci.edu}

\date{December 11, 2026}



\begin{abstract}
The Thomson problem asks how $N$ equal point charges should be placed on the unit sphere to minimize the sum of the reciprocals of their pairwise distances. We prove that for thirteen points the minimizer is unique up to rotations, reflections and relabelling, and that the minimum energy is $58.853230611702448163663915\ldots$. Thirteen is the first number of points after the icosahedron, and no regular arrangement is available.

The proof localizes every low-energy configuration and then applies a quantitative local estimate. Each configuration is described by its \emph{contact pattern}, the graph of pairs whose inner product is at least $1/10$. A finite tree, grown one point at a time, shows that every configuration with energy at most an explicit cap either contains one of $30$ forbidden partial patterns or, after relabelling, has one of $191$ complete patterns. Semidefinite three-point bounds, adapted to the labelled inner-product intervals of a pattern, exclude the forbidden patterns and $190$ of the complete ones. In the remaining cell, a bound with a quadratic penalty places every low-energy configuration within an explicit Gram distance of the candidate. There a sum-of-squares certificate for the energy in local coordinates confines every global minimizer to a ball of radius $3\cdot10^{-12}$, and a uniqueness theorem for critical points finishes the proof. The proof of minimality, uniqueness and the energy enclosure, including the $628$ semidefinite certificates, is formalized in Lean~4 with Mathlib; the formal theorem is checked by the Lean kernel and depends only on the standard axioms. A separate interval-arithmetic argument identifies the minimizer's symmetry group, which is $C_{2v}$.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The Thomson problem}
Place $N$ equal electric charges on the unit sphere $\Sph=\{x\in\R^3:|x|=1\}$. Two charges at points $x_i$ and $x_j$ repel each other with potential energy $1/|x_i-x_j|$, so nearby charges contribute more than distant ones. The total Coulomb energy of $X=(x_0,\ldots,x_{N-1})$ is
\[
 E(X)=\sum_{0\le i<j<N}\frac1{|x_i-x_j|},
\]
with $E(X)=+\infty$ if two points coincide. The \emph{Thomson problem} asks which arrangements have the smallest possible energy. A \emph{global minimizer} has energy no greater than that of any other arrangement of $N$ points, including arrangements of a completely different shape.

Rotating or reflecting a configuration does not change its pairwise distances, and relabelling its points does not change its energy. We write $\OO$ for the orthogonal group of $\R^3$, which contains the rotations and the reflections, and $\Sym_N$ for the permutations of the $N$ labels. Uniqueness throughout this paper means uniqueness up to these transformations.

The problem goes back to J.~J.~Thomson's model of the atom~\cite{Thomson1904}. The closely related problem for the logarithmic energy appears as Smale's seventh problem~\cite{Smale1998}. Extensive numerical searches have produced candidate minimizers for many values of $N$~\cite{ErberHockney1991,WalesUlker2006}; see the monograph~\cite{BHS2019} for background. A numerical search, however, cannot exclude an unexamined configuration of slightly smaller energy. A proof has to control the whole continuous space of configurations, which for $N=13$ has dimension $2\cdot13-3=23$ after rotations are removed.

\subsection{Known results}\label{sec:known}
The minimizers for $N=2,3,4$ are an antipodal pair, an equilateral triangle on a great circle, and the regular tetrahedron. The regular octahedron is optimal for $N=6$~\cite{Yudin1992,KolushovYudin1997}, and the regular icosahedron for $N=12$~\cite{Andreev1996,Andreev1997}. These polyhedra minimize a much larger class of energies, as shown by Cohn and Kumar~\cite{CohnKumar2007}; their proofs use a linear-programming bound that equals the energy of the configuration. The case $N=5$, whose minimizer is the triangular bipyramid, needed a computer-assisted proof by Schwartz~\cite{Schwartz2013,Schwartz2020}.

Computer-assisted proofs have since settled several further cases. For $N=7$, Tran~\cite{TranN7} and Shen~\cite{ShenN7} prove the optimality of the pentagonal bipyramid. Xie proves optimality and uniqueness for $N=9$~\cite{XieN9} and $N=10$~\cite{XieN10}, and the $C_{2v}$ configuration was shown in~\cite{T11} to be the unique minimizer for $N=11$. The present paper settles $N=13$.

\subsection{Main result}
Let $p=(p_0,\ldots,p_{12})\in2^{-60}\mathbb Z^{13\times3}$ be the explicit dyadic table of Section~\ref{sec:reference}. Its rows are unit vectors up to an error below $10^{-18}$, and they approximate a configuration that is invariant under the reflections in the two coordinate planes $x=0$ and $y=0$; together with the identity and the half-turn about the $z$-axis these form the group $C_{2v}$ of order four.

\begin{maintheorem}
There is a configuration $\Pstar=(p^*_0,\ldots,p^*_{12})$ of thirteen pairwise distinct points of $\Sph$ with the following properties. Let $\Estar=E(\Pstar)$.
\begin{enumerate}
\item \textup{(Minimality.)} For every $X\in(\Sph)^{13}$ with pairwise distinct points, $E(X)\ge\Estar$.
\item \textup{(Uniqueness.)} Equality holds if and only if $x_i=Q\,p^*_{\sigma(i)}$ for all $i$, for some $Q\in\OO$ and $\sigma\in\Sym_{13}$.
\item \textup{(Collisions.)} With $E=+\infty$ at collisions, statements \textup{(1)} and \textup{(2)} hold on all of $(\Sph)^{13}$.
\item \textup{(Location.)} $|p^*_{ik}-p_{ik}|\le10^{-10}$ for every $i$ and every coordinate $k$.
\item \textup{(Value.)} $\Estar$ lies in the closed interval
\[
 \Bigl[\frac{58853230611702448163663915796}{10^{27}},\ \frac{58853230611702448163663915898}{10^{27}}\Bigr]
\]
of width $1.02\cdot10^{-25}$.
\end{enumerate}
\end{maintheorem}

In particular, the $13$-point Coulomb energy has a global minimizer, unique up to rotations, reflections and relabelling, and its minimum value is $58.853230611702448163663915\ldots$. The proof gives the location bound $3\cdot10^{-12}+2^{-40}<4\cdot10^{-12}$ in statement~(4).

The Main Theorem is also a theorem of Lean~4 with Mathlib (Section~\ref{sec:lean}). Its statement does not name a particular configuration: statements~(1)--(4) determine $\Pstar$ up to $\OO\times\Sym_{13}$ and place a representative next to the table. Section~\ref{sec:identification} adds a description of the minimizer that is checked with interval arithmetic outside the formal proof and is not used for the Main Theorem: $\Pstar$ is, up to $\OO\times\Sym_{13}$, the unique stationary point in an explicit box of a six-parameter $C_{2v}$-invariant family, its coordinates agree with the table to $2^{-60}$, its symmetry group is exactly $C_{2v}$, and its energy is known to $60$ decimal places.

\subsection{Why thirteen points}\label{sec:why13}
For twelve points the minimizer is the regular icosahedron. For thirteen points the minimizing configuration is much less symmetric: by the supplementary interval-arithmetic argument of Section~\ref{sec:identification}, its symmetry group is exactly $C_{2v}$, of order four, and its six parameters in a $C_{2v}$-invariant family are known through certified enclosures. (Two mirror planes alone would only show that the group contains $C_{2v}$.)

The global pairwise bound used here does not localize: the Legendre bound of Section~\ref{sec:sep} lies about $0.096$ below $\Estar$. Numerically, the energy is also flat near the minimizer: an index-one saddle about $6.9\cdot10^{-4}$ above $\Estar$ connects $\Pstar$ to a relabelled copy of itself, and the softest vibration mode is less than half as stiff as that of the $11$-point minimizer. A proof must therefore separate the minimizer from configurations whose energies differ from $\Estar$ in the fourth decimal place, over the whole $23$-dimensional configuration space. Section~\ref{sec:compare} compares the cases $N=11$ and $N=13$.

\subsection{The strategy in brief}\label{sec:strategy}
We fix an exact rational \emph{energy cap}
\[
 \Ecap=\frac{32354905694875}{2^{39}}=58.8532306117031112\ldots,\qquad \Ecap-\Estar<6.7\cdot10^{-13},
\]
which bounds above the energy of an explicit configuration with rational coordinates. Every global minimizer has energy at most $\Ecap$, and the proof locates all configurations of energy at most $\Ecap$.

\emph{Contact patterns.} For a configuration, call two points \emph{in contact} if their inner product is at least $1/10$, that is, if they are less than about $84^\circ$ apart. The \emph{contact pattern} is the graph of these pairs. For the minimizer it is a triangulation of the sphere with $33$ edges (Figure~\ref{fig:contact}). The threshold $1/10$ lies in a wide gap of the inner products of the minimizer, between $-0.1043$ and $0.3060$. Conversely, a pattern specifies, for every pair, a closed interval for its inner product, and so it defines a region (a \emph{cell}) of configuration space.

\emph{A tree of patterns.} We grow patterns one point at a time, using stored bijections to relabel each retained extension. Finite decision trees cover every extension: each one either contains one of $30$ \emph{forbidden} patterns on $5$ to $7$ points or is retained. Since the forbidden patterns cannot occur at energy at most $\Ecap$, every configuration with $E\le\Ecap$ has some relabelling in one of $191$ labelled \emph{full cells}, given by complete patterns on all thirteen points.

\emph{Three-point bounds on cells.} The forbidden patterns and $190$ of the $191$ full cells are excluded by lower bounds on the energy: every configuration in them has energy greater than $\Ecap$. The bounds are semidefinite three-point bounds in the spirit of Bachoc and Vallentin~\cite{BachocVallentin2008} and de~Laat~\cite{deLaat2020}, adapted to the pattern: each pair of points carries its own interval of inner products and its own polynomial. For a forbidden pattern only some points are constrained, and the remaining \emph{free} points can be arranged arbitrarily; when one bound is too weak, we split the free points according to how many of them touch a chosen pattern vertex, and bound each part separately.

\emph{The candidate cell.} The last full cell contains the minimizer and cannot be excluded. It is cut into $11{,}366$ closed pieces. On $11{,}365$ of them the energy exceeds $\Ecap$. On the central piece, a three-point bound with a quadratic penalty proves that every configuration of energy at most $\Ecap$ has Gram matrix within distance $0.0419$ of the Gram matrix of a reference configuration $q$, the normalization of the table $p$.

\emph{Local theory.} Inside that Gram ball we align the configuration with $q$ by an orthogonal transformation and write it in tangent coordinates $v$ at $q$; then $|v|<41/2000$. An explicit polynomial lower bound for the energy in these coordinates, made positive by a sum-of-squares certificate, gives
\[
 E(X(v))-E(q)\ \ge\ \frac{|v|^2}{256}-10^{-14}|v|
\]
on this whole ball. A global minimizer exists by compactness and has energy at most $E(q)$, so its coordinates satisfy $|v|\le2.56\cdot10^{-12}$. Global minimizers are critical points, and a uniqueness theorem for critical points, based on an exact cubic Taylor identity for $f(t)=(2-2t)^{-1/2}$ and an explicit positive-definiteness certificate, shows that two global minimizers that are aligned with $q$ and both within $10^{-6}$ of $q$ coincide.

\begin{figure}[ht]
\centering
\resizebox{\textwidth}{!}{
\begin{tikzpicture}[
  font=\small,
  every node/.style={align=center},
  box/.style={draw=#1,fill=#1!7,rounded corners=3pt,line width=.6pt,align=center,
              inner xsep=5pt,inner ysep=4pt},
  box/.default=flowGray,
  main/.style={box=okBlue,minimum width=7.4cm},
  side/.style={box=flowGray,minimum width=3.3cm},
  dead/.style={box=okVerm,minimum width=3.3cm},
  arr/.style={-{Stealth[length=2.2mm]},line width=.6pt,black!75},
  lab/.style={font=\footnotesize,fill=white,inner sep=1.5pt},
  node distance=6mm and 5mm]
\definecolor{okBlue}{HTML}{0072B2}%
\definecolor{okVerm}{HTML}{D55E00}%
\definecolor{okGreen}{HTML}{009E73}%
\colorlet{flowGray}{black!60}%
\node[box=flowGray,minimum width=7.4cm] (X) {A configuration $X\in(\Sph)^{13}$};
\node[main,below=11mm of X] (S)
  {\textbf{Separation} (Lemma~\ref{lem:sep}): all $t_{ij}<25/32$};
\node[main,below=of S] (C)
  {\textbf{Pattern cover} (Theorem~\ref{thm:cover}): after relabelling,\\
   $X$ has a forbidden pattern or lies in one of $191$ full cells};
\node[dead,right=5mm of C] (F)
  {\textbf{$30$ forbidden patterns,}\\ \textbf{$190$ full cells}\\ $E>\Ecap$ (Sections~\ref{sec:exclusions}, \ref{sec:cells})};
\node[main,below=of C] (A)
  {\textbf{Candidate cell} (Proposition~\ref{prop:A}):\\
   $11{,}365$ pieces with $E>\Ecap$; on the last piece\\
   $\Gt(X_\sigma)<0.041843$};
\node[main,below=of A] (B)
  {\textbf{Registration and collar} (Proposition~\ref{prop:B}): if $E(X)\le E(q)$,\\
   then $\|UX_\sigma-q\|\le3\cdot10^{-12}$ for some $U\in\OO$};
\node[main,below=of B] (L)
  {\textbf{Uniqueness} (Proposition~\ref{prop:C}): a global minimizer $\Pstar$\\
   exists, and all global minimizers lie in $\Orb(\Pstar)$};
\node[side,left=5mm of S] (col)
  {\textbf{Collision}\\ $E(X)=+\infty$};
\node[side,right=5mm of S] (high)
  {\textbf{High energy}\\ $E(X)>E(\Pstar)$};
\node[box=okGreen,minimum width=8.6cm,below=8mm of L,line width=.9pt] (M)
  {\textbf{Main Theorem}\enspace $E(X)\ge\Estar$, with equality if and only if\\
   $x_i=Q\,p^*_{\sigma(i)}$ for some $Q\in\OO$ and $\sigma\in\Sym_{13}$};
\draw[arr] (X.south) -- node[lab,pos=.5] {distinct points, $E(X)\le\Estar<\Ecap$} (S.north);
\draw[arr] (X.west) -| (col.north);
\draw[arr] (X.east) -| (high.north);
\draw[arr] (S) -- (C);
\draw[arr] (C) -- (F);
\draw[arr] (C) -- (A);
\draw[arr] (A) -- (B);
\draw[arr] (B) -- (L);
\draw[arr] (L) -- (M);
\draw[arr] (col.south) |- (M.west);
\draw[arr] (high.south) |- (M.east);
\end{tikzpicture}}
\caption{Structure of the proof. Configurations with a collision or with energy above the cap $\Ecap$ have energy greater than $\Estar$. Every other configuration is relabelled into one of the $191$ full cells or contains a forbidden pattern (Section~\ref{sec:cover}); forbidden patterns and $190$ cells have energy above $\Ecap$ (Sections~\ref{sec:exclusions} and~\ref{sec:cells}); the candidate cell is reduced to a Gram ball of radius $0.0419$, and the registration, the radial collar and the uniqueness theorem (Sections~\ref{sec:basin} and~\ref{sec:local}) show that all global minimizers form one orbit.}\label{fig:proof-flow}
\end{figure}

Two ingredients may be of use elsewhere. The first is the occupancy split (Section~\ref{sec:occupancy}): the free points of a partial pattern are distributed according to how many of them are in contact with a given pattern vertex, and a covering lemma accounts for ties and relabellings. The second is the radial collar (Section~\ref{sec:collar}): the energy is bounded below on each pair by an explicit polynomial of degree four in tangent coordinates, with a rigorous remainder, and the sum over the pairs is certified by one sum-of-squares identity with multipliers for the unit ball and the rotation gauge. It turns a Gram-ball localization directly into a quantitative distance bound.

\subsection{Computer assistance and formal verification}
The proof is computer-assisted. Each of its finitely many numerical inequalities is established by a certificate: rational and integer data from which a checker decides the inequality by exact arithmetic. The proof of the Main Theorem is formalized in the interactive theorem prover Lean~4~\cite{Lean4} with its mathematical library Mathlib~\cite{Mathlib}. Every certificate is evaluated by the Lean kernel itself, through a checker whose soundness is a theorem of Lean, and the Main Theorem is a single Lean theorem that depends only on the three standard axioms of Lean (Section~\ref{sec:lean}). The certificates were also verified by independent checkers in exact rational arithmetic (Appendix~\ref{sec:verification}). The supplementary results of Section~\ref{sec:identification} use, in addition, rigorous ball arithmetic.

\subsection{Organization}
Section~\ref{sec:compare} compares the problem with the $11$-point problem. Section~\ref{sec:notation} fixes notation and constants, and Section~\ref{sec:candidate} the reference data. Section~\ref{sec:reduction} states three propositions and derives the Main Theorem from them. Section~\ref{sec:typed} proves the three-point bound that underlies every energy certificate. Sections~\ref{sec:cover}--\ref{sec:cells} prove the localization (Proposition~\ref{prop:A}): separation and the pattern cover, the exclusion of the forbidden patterns, and the full cells. Section~\ref{sec:basin} proves the registration and the radial collar (Proposition~\ref{prop:B}), and Section~\ref{sec:local} the uniqueness theorem for critical points (Proposition~\ref{prop:C}). Section~\ref{sec:identification} identifies the minimizer with a symmetric stationary configuration. Section~\ref{sec:lean} describes the Lean formalization, and Section~\ref{sec:limitations} contains concluding remarks. The appendices list the constants, the forbidden patterns, the certificate statistics and the external checkers.

\section{What makes thirteen points different from eleven}\label{sec:compare}

Both minimizers have the symmetry group $C_{2v}$, and both proofs follow the same outline: a global argument that confines low-energy configurations to a neighbourhood of the candidate, followed by a local theorem. The two problems differ in ways that prevent a direct transfer of the $11$-point method~\cite{T11}. Numbers marked \emph{(num.)} are numerical values; all other numbers are proved in this paper or in~\cite{T11}.

\subsection{Symmetry and parameters}
The $11$-point minimizer is a point of a five-parameter $C_{2v}$-invariant family; the $13$-point minimizer is a point of a six-parameter family (Section~\ref{sec:identification}), with one point on the axis of the half-turn, four points on each mirror plane and four points in a generic orbit. In both cases the centre of charge is off the centre of the sphere: $\sum_i p^*_i\approx(0,0,-0.0132)$ for $N=11$ and $\approx(0,0,-0.0088)$ for $N=13$ (num.), so no balancing identity from symmetry is available. The configuration space modulo rotations has dimension $19$ for $N=11$ and $23$ for $N=13$.

\subsection{Global bounds}
For $N=11$ a single four-point semidefinite bound of degree $9$ comes within $4.32\cdot10^{-7}$ of the minimum energy~\cite{T11}. The proof there exploits that the gap is tiny: it decomposes $E-L_{\mathrm{rig}}$ into non-negative quadruple contributions and uses the small slack budget to place the remaining points. The certificate behind this decomposition is large; its score polynomial has degree $18$ and $134{,}596$ monomials~\cite{T11}.

For $N=13$ the global bounds of low degree are far from $\Estar$. The Legendre bound of Section~\ref{sec:sep} gives $58.757$, about $0.096$ below $\Estar$; a pattern-blind three-point bound of degree $6$, strengthened by univariate pair terms, stays about $0.09$ below $\Estar$ (num.). We therefore localize first and bound afterwards: each certificate in this paper holds on a cell, where the inner products are confined to known intervals, and $626$ of the $628$ certificates have degree $6$ to $10$.

\subsection{Competing configurations and margins}
The difficulty of any localization is measured by how cheaply a configuration can leave the candidate's cell. Table~\ref{tab:compare} collects the relevant quantities. The \emph{crossing cost} is the smallest energy increase over $\Estar$ at which some pair inner product reaches the threshold of the pattern. It is $2.3$ times smaller for $N=13$ than for $N=11$. In a numerical experiment, all $400$ random starts of a local optimizer converged to $\Pstar$, and no competing local minimum was observed; an index-one saddle at $\Estar+6.9\cdot10^{-4}$ connects $\Pstar$ to a relabelled copy of itself (num.). Twelve labelled cells that differ from the candidate's cell in a single pair, and further cells that differ in two pairs, contain configurations within $2.2\cdot10^{-3}$ of $\Estar$ (num.); each of them must be excluded with a margin of the same order. The certified margins in this paper reflect this: the eight cells nearest to the candidate's are excluded with margins between $1.8\cdot10^{-4}$ and $2.2\cdot10^{-3}$, and the smallest margin of any certificate is $5.5\cdot10^{-5}$ (Section~\ref{sec:limitations}).

The number of distinct complete patterns grows quickly with the energy window. Counting the labelled $13$-point patterns, up to relabelling, that contain a configuration within $\Delta$ of $\Estar$ gives $22$, $856$, $1{,}435$ and at least $19{,}964$ for $\Delta=0.03$, $0.05$, $0.1$ and $0.2$ (num.). We therefore exclude partial patterns before the enumeration is complete. On the other hand, partial patterns whose minimum energy is close to $\Estar$ are expensive to exclude. Section~\ref{sec:cover} balances the two.

\begin{table}[ht]
\centering
\caption{Comparison of the two problems. Entries marked (num.) are numerical values. The proof certifies for $N=13$ the lower bounds $1/64$ for $\kappa$ (Lemma~\ref{lem:coercive}) and $17/4$ for $\sigma^2$ (Certified fact~\ref{cert:reference}). The local radius is the ratio $\kappa/\max|C|$ of the smallest stiffness to the largest cubic coefficient on unit tangent vectors.}\label{tab:compare}
{\small
\begin{tabular}{@{}lll@{}}
\toprule
 & $N=11$ & $N=13$\\
\midrule
symmetry group, parameters & $C_{2v}$, $5$ & $C_{2v}$, $6$\\
dimension modulo rotations & $19$ & $23$\\
contact threshold, crossing cost (num.) & $-0.08$, $1.6\cdot10^{-3}$ & $0.10$, $6.9\cdot10^{-4}$\\
two smallest stiffnesses, gauge-tangent space (num.) & $0.0453$, $0.0524$ & $0.0193$, $0.0387$\\
$\kappa$ (stiffness bound with constraint penalty) & $0.0453$ (num.) & $0.0192$ (num.)\\
$\sigma^2$ & $3.558$ (num.) & $4.2517$ (num.)\\
$\max|C|$ on unit tangent vectors (num.) & $\gtrsim2.46$ & $\gtrsim3.85$\\
local radius $\kappa/\max|C|$ (num.) & $0.018$ & $0.0050$\\
gap of the cheapest certified global bound & $4.32\cdot10^{-7}$ (four-point) & $\approx0.096$ (two-point)\\
\bottomrule
\end{tabular}
}
\end{table}

\subsection{The local problem}
The local theorem must take over where the global argument stops, so its radius sets the precision that the global argument must reach. For $N=11$ a Putinar-type certificate proves $E-\Estar\ge d^2/500$ on a ball of radius $1/5$ in configuration space~\cite{T11}. For $N=13$ the minimizer is softer and the cubic Taylor term relatively larger (Table~\ref{tab:compare}): bounding the cubic term by the smallest stiffness gives a positive quadratic lower bound only for displacements below about $0.005$, whereas the global argument reaches the Gram distance $0.0419$, which corresponds to tangent displacements up to $41/2000$ (Lemma~\ref{lem:R1}). We close this gap with the radial collar (Theorem~\ref{thm:collar}): on each pair, the energy is bounded below by an explicit polynomial of degree four in tangent coordinates, with a rigorous remainder of order five, and the sum over the $78$ pairs is shown to be at least $|v|^2/256$ minus a tiny linear term by one sum-of-squares certificate on the whole ball. The certificate retains all terms through degree four of the cubic minorant in tangent coordinates, with a rigorously bounded fifth-order tail, so no comparison of the cubic term with the quadratic one is needed. Close to the minimizer, at distance $10^{-6}$, the crude comparison suffices, and a uniqueness theorem for critical points (Proposition~\ref{prop:C}) finishes the proof.

\subsection{Scale}
The $11$-point proof uses three count certificates, one global four-point certificate and a frame cover with about $3.2\cdot10^4$ scan nodes~\cite{T11}. The $13$-point proof uses one linear-programming certificate, $628$ semidefinite certificates of degrees $6$ to $12$, a cover tree with about $3.2\cdot10^6$ nodes, $30$ forbidden patterns ($9$ of them by split trees with $262$ certificates and one by a refinement graph with $45$ certificates) and $191$ full cells, one of which is split into $11{,}366$ pieces. The local analysis uses one sum-of-squares certificate with Gram matrices of orders $377$ and $26$ and two additional positive-definiteness certificates of order $39$, for registration and coercivity respectively. Appendix~\ref{app:stats} gives the details. The Lean kernel checks all of it in about $58$ single-core hours (Section~\ref{sec:lean}).

\section{Notation and constants}\label{sec:notation}

\subsection{Configurations and the energy}
Throughout, $N=13$ and $X=(x_0,\dots,x_{12})\in(\Sph)^{13}$. We write $t_{ij}=\ip{x_i}{x_j}$ and $t(X)=(t_{ij})_{i<j}\in[-1,1]^{78}$ for the vector of the $78$ inner products, and
\[
 f(t)=(2-2t)^{-1/2}\quad(-1\le t<1),\qquad E(X)=\sum_{i<j}f(t_{ij}),
\]
since $|x_i-x_j|^2=2-2t_{ij}$. Let $\Conf\subset(\Sph)^{13}$ be the open set of configurations with pairwise distinct points. The group $\mathcal G=\OO\times\Sym_{13}$ acts on $(\Sph)^{13}$ by $(Q,\sigma)\cdot X=(Qx_{\sigma(0)},\dots,Qx_{\sigma(12)})$; we write $X_\sigma=(x_{\sigma(0)},\dots,x_{\sigma(12)})$. The action preserves $\Conf$ and $E$, and $t(X_\sigma)_{ij}=t(X)_{\sigma(i)\sigma(j)}$. The orbit of $X$ is $\Orb(X)=\mathcal G\cdot X$.

All norms of vectors in $\R^{78}$ are Euclidean, over the $78$ upper-triangular entries. For a reference vector $\tau\in\R^{78}$ the \emph{Gram distance} is
\[
 \Gt(X)=\|t(X)-\tau\|=\Bigl(\sum_{i<j}(t_{ij}-\tau_{ij})^2\Bigr)^{1/2}.
\]

\subsection{The constants}\label{sec:constants}
The proof uses the following exact rational constants:
\[
 \Ecap=\frac{32354905694875}{2^{39}},\qquad
 \theta=\frac1{10},\qquad
 \tone=\frac{25}{32},
\]
the \emph{energy cap}, the \emph{contact threshold} and the \emph{separation bound}.
Numerically $\Ecap=58.85323061170311120804\ldots$ and $\Ecap-\Estar=6.6304\ldots\cdot10^{-13}$. Appendix~\ref{app:constants} lists all constants. Rational thresholds are rounded in the safe direction. Decimal values in the text are truncated when they are lower bounds and rounded up when they are upper bounds.

\subsection{Patterns and cells}\label{sec:patterns}
A \emph{pattern} on $k$ vertices is a simple graph $g$ on $\{0,\dots,k-1\}$. A tuple $(y_0,\dots,y_{k-1})$ of unit vectors \emph{has} $g$ if
\[
 \ip{y_a}{y_b}\in[\theta,\tone]\ \text{ if } ab\in g,\qquad
 \ip{y_a}{y_b}\in[-1,\theta]\ \text{ if } ab\notin g .
\]
Both intervals are closed; a pair with inner product exactly $\theta$ satisfies both conditions, so ties belong to every pattern that could claim them. For $X\in\Conf$ and an injective map $\varphi:\{0,\dots,k-1\}\to\{0,\dots,12\}$, we say that $X$ \emph{has $g$ at $\varphi$} if $(x_{\varphi(0)},\dots,x_{\varphi(k-1)})$ has $g$.

A \emph{cell} is a family $I=(I_{ij})_{i<j}$ of $78$ closed rational intervals in $[-1,1]$, and $X$ \emph{lies in} $I$ if $t_{ij}\in I_{ij}$ for all $i<j$. The \emph{full cell} $C(g)$ of a pattern $g$ on $13$ vertices has $I_{ij}=[\theta,\tone]$ on edges and $[-1,\theta]$ on non-edges.

The \emph{contact pattern} of the reference configuration $q$ of Section~\ref{sec:reference} at threshold $\theta$ has $33$ edges; it is the triangulation shown in Figure~\ref{fig:contact}. The inner products of $q$ avoid the interval $(-0.1043,0.3060)$, so the threshold $\theta=1/10$ is far from all of them; since every point of $\Pstar$ lies within $3\cdot10^{-12}$ of the corresponding point of $q$, the same holds for $\Pstar$.

\begin{figure}[ht]
\centering
\begin{minipage}{0.5\textwidth}\centering\input{figs/configuration.tex}\end{minipage}%
\begin{minipage}{0.48\textwidth}\centering
\begin{tikzpicture}
\definecolor{okBlue}{HTML}{0072B2}\definecolor{okVerm}{HTML}{D55E00}
\draw[black!70,line width=.6pt] (0.037,-0.134) -- (-0.349,-0.206);
\draw[black!70,line width=.6pt] (0.037,-0.134) -- (0.405,0.004);
\draw[black!70,line width=.6pt] (0.037,-0.134) -- (0.175,-0.632);
\draw[black!70,line width=.6pt] (0.037,-0.134) -- (-0.075,0.271);
\draw[black!70,line width=.6pt] (-0.349,-0.206) -- (0.175,-0.632);
\draw[black!70,line width=.6pt] (-0.349,-0.206) -- (-0.075,0.271);
\draw[black!70,line width=.6pt] (-0.349,-0.206) -- (-0.714,-0.783);
\draw[black!70,line width=.6pt] (-0.349,-0.206) -- (-0.659,0.242);
\draw[black!70,line width=.6pt] (0.405,0.004) -- (0.175,-0.632);
\draw[black!70,line width=.6pt] (0.405,0.004) -- (-0.075,0.271);
\draw[black!70,line width=.6pt] (0.405,0.004) -- (1.015,-0.304);
\draw[black!70,line width=.6pt] (0.405,0.004) -- (0.440,0.547);
\draw[black!70,line width=.6pt] (-2.317,0.626) -- (1.664,1.730);
\draw[black!70,line width=.6pt] (-2.317,0.626) -- (0.627,-2.260);
\draw[black!70,line width=.6pt] (-2.317,0.626) -- (-0.260,0.939);
\draw[black!70,line width=.6pt] (-2.317,0.626) -- (-0.714,-0.783);
\draw[black!70,line width=.6pt] (-2.317,0.626) -- (-0.659,0.242);
\draw[black!70,line width=.6pt] (1.664,1.730) -- (0.627,-2.260);
\draw[black!70,line width=.6pt] (1.664,1.730) -- (-0.260,0.939);
\draw[black!70,line width=.6pt] (1.664,1.730) -- (1.015,-0.304);
\draw[black!70,line width=.6pt] (1.664,1.730) -- (0.440,0.547);
\draw[black!70,line width=.6pt] (0.175,-0.632) -- (0.627,-2.260);
\draw[black!70,line width=.6pt] (0.175,-0.632) -- (-0.714,-0.783);
\draw[black!70,line width=.6pt] (0.175,-0.632) -- (1.015,-0.304);
\draw[black!70,line width=.6pt] (-0.075,0.271) -- (-0.260,0.939);
\draw[black!70,line width=.6pt] (-0.075,0.271) -- (-0.659,0.242);
\draw[black!70,line width=.6pt] (-0.075,0.271) -- (0.440,0.547);
\draw[black!70,line width=.6pt] (0.627,-2.260) -- (-0.714,-0.783);
\draw[black!70,line width=.6pt] (0.627,-2.260) -- (1.015,-0.304);
\draw[black!70,line width=.6pt] (-0.260,0.939) -- (-0.659,0.242);
\draw[black!70,line width=.6pt] (-0.260,0.939) -- (0.440,0.547);
\draw[black!70,line width=.6pt] (-0.714,-0.783) -- (-0.659,0.242);
\draw[black!70,line width=.6pt] (1.015,-0.304) -- (0.440,0.547);
\node[circle,draw=okBlue,fill=white,line width=.6pt,inner sep=1pt,minimum size=4.2mm,font=\scriptsize] at (0.037,-0.134) {0};
\node[circle,draw=okBlue,fill=white,line width=.6pt,inner sep=1pt,minimum size=4.2mm,font=\scriptsize] at (-0.349,-0.206) {1};
\node[circle,draw=okBlue,fill=white,line width=.6pt,inner sep=1pt,minimum size=4.2mm,font=\scriptsize] at (0.405,0.004) {2};
\node[circle,draw=okBlue,fill=white,line width=.6pt,inner sep=1pt,minimum size=4.2mm,font=\scriptsize] at (-2.317,0.626) {3};
\node[circle,draw=okBlue,fill=white,line width=.6pt,inner sep=1pt,minimum size=4.2mm,font=\scriptsize] at (1.664,1.730) {4};
\node[circle,draw=okBlue,fill=white,line width=.6pt,inner sep=1pt,minimum size=4.2mm,font=\scriptsize] at (0.175,-0.632) {5};
\node[circle,draw=okBlue,fill=white,line width=.6pt,inner sep=1pt,minimum size=4.2mm,font=\scriptsize] at (-0.075,0.271) {6};
\node[circle,draw=okBlue,fill=white,line width=.6pt,inner sep=1pt,minimum size=4.2mm,font=\scriptsize] at (0.627,-2.260) {7};
\node[circle,draw=okBlue,fill=white,line width=.6pt,inner sep=1pt,minimum size=4.2mm,font=\scriptsize] at (-0.260,0.939) {8};
\node[circle,draw=okBlue,fill=white,line width=.6pt,inner sep=1pt,minimum size=4.2mm,font=\scriptsize] at (-0.714,-0.783) {9};
\node[circle,draw=okBlue,fill=white,line width=.6pt,inner sep=1pt,minimum size=4.2mm,font=\scriptsize] at (1.015,-0.304) {10};
\node[circle,draw=okBlue,fill=white,line width=.6pt,inner sep=1pt,minimum size=4.2mm,font=\scriptsize] at (-0.659,0.242) {11};
\node[circle,draw=okBlue,fill=white,line width=.6pt,inner sep=1pt,minimum size=4.2mm,font=\scriptsize] at (0.440,0.547) {12};
\end{tikzpicture}\end{minipage}
\caption{The minimizer $\Pstar$. Left: orthographic view; the mirror planes $x=0$ (green) and $y=0$ (purple) meet the sphere in great circles, and contact edges (inner product at least $1/10$) are drawn as geodesic arcs, dotted on the far side. The two nearly antipodal pairs $\{5,8\}$ and $\{6,7\}$, with inner product $\approx-0.99867$, are joined by vermilion chords. Right: the contact pattern, a triangulation with $33$ edges and vertex degrees $4$ (vertex $0$), $6$ (vertices $5,6$) and $5$ (all others), drawn by stereographic projection. Coordinates from the reference table of Section~\ref{sec:reference}.}\label{fig:contact}
\end{figure}

\subsection{The cubic Taylor identity}
The following identity, verified symbolically, lets us bound $f$ from below by polynomials with no remainder term.

\begin{lemma}[Cubic minorant]\label{lem:cubic}
For $t_0,t<1$ put $u=(2-2t_0)^{1/2}$, $s=(2-2t)^{1/2}$ and $w=f(t_0)=1/u$. Then
\[
 f(t)-\Bigl(w+w^3(t-t_0)+\tfrac32w^5(t-t_0)^2+\tfrac52w^7(t-t_0)^3\Bigr)
 =\frac{(u-s)^4(5s^3+20s^2u+29su^2+16u^3)}{16\,s\,u^7}\ \ge0 ,
\]
and $f(t)-w-w^3(t-t_0)=(u-s)^2(2u+s)/(2su^3)\ge0$. The coefficients are $f'(t_0)=w^3$, $f''(t_0)/2=\frac32w^5$, $f'''(t_0)/6=\frac52w^7$, and all derivatives $f^{(k)}(t)=c_k(2-2t)^{-(2k+1)/2}$ ($c_1=1$, $c_2=3$, $c_3=15$, \dots) are positive and increasing on $[-1,1)$.
\end{lemma}

\begin{proof}
Substitute $t=1-s^2/2$ and $t_0=1-u^2/2$; both sides become rational functions of $s,u>0$, and the identity is a polynomial identity after clearing the denominator $16su^7$. Each factor on the right is non-negative. The derivative formula follows by induction.
\end{proof}

Consequently, for every $t_0<1$, the cubic Taylor polynomial $T_3(t;t_0)$ of $f$ at $t_0$ satisfies $T_3(t;t_0)\le f(t)$ for all $t<1$. This is used in three ways: in the sign conditions of the semidefinite certificates (Section~\ref{sec:typed}), where $T_3$ with a dyadic expansion point serves as a polynomial minorant on short intervals; in the radial collar (Section~\ref{sec:collar}), where it gives a lower bound on each pair term near the reference configuration; and in the uniqueness theorem (Section~\ref{sec:local}), where it compares the energies of two nearby configurations with an exactly controlled remainder.

\section{The reference configuration}\label{sec:candidate}

The proof works with explicit dyadic data near the minimizer. No property of the minimizer is assumed: the minimizer is obtained in Section~\ref{sec:reduction} by compactness, and the data serve only to locate it.

\subsection{Reference data}\label{sec:reference}
The data are the following.
\begin{itemize}
\item A table $p=(p_0,\dots,p_{12})\in2^{-60}\mathbb Z^{13\times3}$ (Table~\ref{tab:table}) and its normalization $q_i=p_i/|p_i|$, the \emph{reference configuration}. The table approximates the configuration with $C_{2v}$ symmetry of Section~\ref{sec:identification}; the proof does not use this.
\item A reference Gram vector $\tau\in2^{-60}\mathbb Z^{78}$.
\item A configuration $W=(w_0,\dots,w_{12})$ of exactly unit vectors with rational coordinates, $w_i=a_i/d_i$ with $a_i\in\mathbb Z^3$, $d_i\in\mathbb Z$ and $|a_i|=d_i$. It is the image of dyadic parameters under the inverse stereographic projection, which maps rational points to rational points of the sphere.
\end{itemize}
For $x\in(\R^3)^{13}$ we use the linear forms and the gauge form at $q$,
\[
 L_{ij}(x)=\ip{q_i}{x_j}+\ip{x_i}{q_j},\qquad
 \pi_q(x)=\sum_i\ip{q_i}{x_i}^2+\Bigl|\sum_iq_i\times x_i\Bigr|^2 .
\]
The first sum in $\pi_q$ vanishes on vectors tangent to the sphere at $q$, and the second on vectors orthogonal to the infinitesimal rotations of $q$.

\begin{table}[ht]
\centering
\caption{The reference table: $p_{ik}=N_{ik}/2^{60}$ with the integers $N_{ik}$ below, as in the file \texttt{N13/Candidate.lean} of the formal proof (lines 38--57, definitions \texttt{pNum} and \texttt{candidate}).}\label{tab:table}
{\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$i$ & $N_{i0}$ & $N_{i1}$ & $N_{i2}$\\
\midrule
0 & $0$ & $0$ & $1152921504606846976$\\
1 & $0$ & $912426849120461523$ & $704773183931555682$\\
2 & $0$ & $-912426849120461523$ & $704773183931555682$\\
3 & $0$ & $582506015853019758$ & $-994944590055123305$\\
4 & $0$ & $-582506015853019758$ & $-994944590055123305$\\
5 & $998056158895080735$ & $0$ & $577158469985941755$\\
6 & $-998056158895080735$ & $0$ & $577158469985941755$\\
7 & $966927325495151478$ & $0$ & $-627916828087692884$\\
8 & $-966927325495151478$ & $0$ & $-627916828087692884$\\
9 & $668858930612929588$ & $931333324844630309$ & $-120307791759679612$\\
10 & $668858930612929588$ & $-931333324844630309$ & $-120307791759679612$\\
11 & $-668858930612929588$ & $931333324844630309$ & $-120307791759679612$\\
12 & $-668858930612929588$ & $-931333324844630309$ & $-120307791759679612$\\
\bottomrule
\end{tabular}
}
\end{table}

\begin{certificate}[Reference data]\label{cert:reference}
The following hold.
\begin{enumerate}
\item $|q_{ik}-p_{ik}|\le2^{-40}$ for all $i,k$, and $\ip{q_i}{q_j}\le5/8$ for $i\ne j$.
\item $\bigl(\sum_{i<j}(\ip{q_i}{q_j}-\tau_{ij})^2\bigr)^{1/2}\le\eta_\tau:=10^{-16}$.
\item $\sum_i\ip{q_i}{x}^2\ge4|x|^2$ for every $x\in\R^3$, that is, $\sum_iq_iq_i^{\mathsf T}\succeq4I$.
\item $\sum_{i<j}L_{ij}(x)^2+64\,\pi_q(x)\ge\frac{17}{4}|x|^2$ for every $x\in(\R^3)^{13}$.
\item $E(q)$ lies in an explicit rational interval $[E_q^-,E_q^+]$ with $E_q^+\le\Ecap$ and $E_q^-\ge e_-+6.4\cdot10^{-27}$, where $e_-$ is the left end of the interval in statement~(5) of the Main Theorem.
\item $W$ consists of pairwise distinct points, $|w_{ik}-p_{ik}|\le10^{-10}$ for all $i,k$, and $e_-\le E(W)\le e_+<\Ecap$, where $e_+$ is the right end of the interval in statement~(5).
\end{enumerate}
\end{certificate}

Each item is decided by exact rational arithmetic on the data. Square roots never occur: the normalizations $|p_i|^{-1}$ and the reciprocal distances $|q_i-q_j|^{-1}$ and $|w_i-w_j|^{-1}$ are enclosed in rational intervals whose endpoints are checked by comparing squares, and the inner products $\ip{q_i}{q_j}=\ip{p_i}{p_j}/(|p_i||p_j|)$ are enclosed in the same way. Items~(3) and~(4) are statements about rational quadratic forms. After the substitution $x_i=|p_i|z_i$, the form in~(4) becomes a quadratic form in $z$ whose coefficients are rational functions of the entries of $p$ and of the squared norms $|p_i|^2$; its $39\times39$ matrix, and the $3\times3$ matrix of~(3), are shown to be positive definite by integer Cholesky witnesses (Section~\ref{sec:lean}).

Item~(6) gives an explicit competitor: every global minimizer of $E$ has energy at most $e_+<\Ecap$, and $\Estar\le e_+$. Item~(5) gives $E(q)\le\Ecap$, and it provides the lower end of the energy interval of the Main Theorem (Section~\ref{sec:reduction}). Numerically, $\bigl||p_i|-1\bigr|<4\cdot10^{-19}$, $|w_{ik}-p_{ik}|<4\cdot10^{-19}$, the interval for $E(q)$ has width $8.8\cdot10^{-29}$, $E(q)-e_-\approx1.0095\cdot10^{-25}$, $e_+-E(q)\approx1.05\cdot10^{-27}$ and $\Ecap-E(q)\approx6.6304\cdot10^{-13}$; the proof uses only the inequalities stated in the certified fact.

\section{The main theorem and its reduction to three propositions}\label{sec:reduction}

The Main Theorem follows from three propositions. The first is global and combinatorial, the other two are local and analytic. Recall $\Gt(X)=\|t(X)-\tau\|$ with the reference Gram vector $\tau$ of Section~\ref{sec:reference}, and let $\|\cdot\|$ also denote the Euclidean norm on $(\R^3)^{13}=\R^{39}$. A configuration $Y\in(\Sph)^{13}$ is \emph{aligned} with $q$ if
\[
 \sum_i\ip{q_i}{Uy_i}\le\sum_i\ip{q_i}{y_i}\qquad\text{for every }U\in\OO,
\]
that is, if $U=I$ minimizes $\|UY-q\|$ over $\OO$. Every $Y$ has an aligned image $UY$, since $\OO$ is compact. Put
\[
 \delta_A=\frac{418425177}{10^{10}}+\frac{49}{10^{9}}=0.0418425667 .
\]

\begin{proposition}[A: localization]\label{prop:A}
For every $X\in\Conf$ with $E(X)\le\Ecap$ there is $\sigma\in\Sym_{13}$ with $\Gt(X_\sigma)\le\delta_A$.
\end{proposition}

\begin{proposition}[B: registration and collar]\label{prop:B}
Let $X\in(\Sph)^{13}$ and $\sigma\in\Sym_{13}$ with $\Gt(X_\sigma)\le\delta_A$ and $E(X)\le E(q)$. Then there is $U\in\OO$ such that $UX_\sigma$ is aligned with $q$ and
\[
 \|UX_\sigma-q\|\le3\cdot10^{-12},\qquad E(X)\ge E(q)-6.4\cdot10^{-27}.
\]
\end{proposition}

\begin{proposition}[C: uniqueness near a critical point]\label{prop:C}
Let $Z,Z'\in\Conf$ be aligned with $q$, with $\|Z-q\|\le10^{-6}$ and $\|Z'-q\|\le10^{-6}$. If $Z$ is a critical point of $E$ on $(\Sph)^{13}$ and $E(Z')\le E(Z)$, then $Z'=Z$.
\end{proposition}

Proposition~\ref{prop:A} is proved in Sections~\ref{sec:cover}--\ref{sec:cells}, Proposition~\ref{prop:B} in Section~\ref{sec:basin}, and Proposition~\ref{prop:C} in Section~\ref{sec:local}. Two elementary facts complete the argument. For $Y\in\Conf$ write $F_i(Y)=\sum_{j\ne i}f'(\ip{y_i}{y_j})\,y_j$ for the ambient gradient with respect to $y_i$ of the extension $Y\mapsto\sum_{i<j}f(\ip{y_i}{y_j})$ of $E$ to a neighbourhood of $Y$ in $(\R^3)^{13}$; a configuration $Y\in\Conf$ is a \emph{critical point} of $E$ on $(\Sph)^{13}$ if $\ip{w}{F_i(Y)}=0$ for every $i$ and every $w\perp y_i$.

\begin{lemma}[Global minimizers]\label{lem:gmin}
$E$ attains its minimum on $\Conf$, and every global minimizer is a critical point.
\end{lemma}

\begin{proof}
By Certified fact~\ref{cert:reference}(6), $W\in\Conf$ and $E(W)\le e_+$. The set $K=\{X\in\Conf:E(X)\le e_+\}$ is non-empty, and it is compact: each term of $E$ is positive, so $E(X)\le e_+$ forces $|x_i-x_j|\ge1/e_+$ for $i\ne j$, hence $K$ is a closed subset of $(\Sph)^{13}$ on which $E$ is continuous. A minimizer of $E$ on $K$ minimizes $E$ on $\Conf$. Let $Y$ be a global minimizer, $w\perp y_i$, and let $Y(s)$ replace $y_i$ by $(y_i+sw)/|y_i+sw|$. For small $|s|$ the points stay distinct, $E(Y(s))\ge E(Y)$, and $\frac{d}{ds}E(Y(s))|_{s=0}=\ip{w}{F_i(Y)}$, since the curve has velocity $w$ at $s=0$. Hence $\ip{w}{F_i(Y)}=0$.
\end{proof}

\begin{proof}[Proof of the Main Theorem, given Propositions~\ref{prop:A}--\ref{prop:C}]
By Certified fact~\ref{cert:reference}(1), the points of $q$ are distinct, so $q\in\Conf$.

\emph{Every global minimizer is close to $q$ after relabelling and alignment.} Let $Y$ be a global minimizer. Then $E(Y)\le E(W)\le e_+<\Ecap$ and $E(Y)\le E(q)$. Proposition~\ref{prop:A} gives $\sigma$ with $\Gt(Y_\sigma)\le\delta_A$, and Proposition~\ref{prop:B} gives $U\in\OO$ such that $Y'=UY_\sigma$ is aligned with $q$ and $\|Y'-q\|\le3\cdot10^{-12}$. The configuration $Y'$ is again a global minimizer, since $E$ is invariant under $\OO\times\Sym_{13}$.

\emph{Definition of $\Pstar$.} By Lemma~\ref{lem:gmin} a global minimizer exists; let $\Pstar$ be its relabelled and aligned image $Y'$ as above. Then $\Pstar$ is a global minimizer, a critical point by Lemma~\ref{lem:gmin}, aligned with $q$, and $\|\Pstar-q\|\le3\cdot10^{-12}$.

\emph{All global minimizers form one orbit.} Let $Y$ be a global minimizer and $Y'=UY_\sigma$ as above. Proposition~\ref{prop:C}, applied with $Z=\Pstar$ and $Z'=Y'$, gives $Y'=\Pstar$, since $E(Y')=E(\Pstar)$. Hence $Y\in\Orb(\Pstar)$.

\emph{Statements (1)--(3).} Since $\Pstar$ is a global minimizer, $E(X)\ge\Estar$ for every $X\in\Conf$. If $E(X)=\Estar$, then $X$ is a global minimizer, so $X\in\Orb(\Pstar)$; conversely every element of $\Orb(\Pstar)$ lies in $\Conf$ and has energy $\Estar$. Improper $Q\in\OO$ are included. If $x_i=x_j$ for some $i\ne j$, then $E(X)=+\infty>\Estar$, and $X\notin\Orb(\Pstar)$, since the points of $\Pstar$ are distinct.

\emph{Statement (4).} For all $i,k$, $|p^*_{ik}-p_{ik}|\le|p^*_i-q_i|+|q_{ik}-p_{ik}|\le3\cdot10^{-12}+2^{-40}<10^{-10}$ by Certified fact~\ref{cert:reference}(1).

\emph{Statement (5).} $\Estar\le E(W)\le e_+$ by Certified fact~\ref{cert:reference}(6). Proposition~\ref{prop:B}, applied to $\Pstar$ with $\sigma=\mathrm{id}$, and Certified fact~\ref{cert:reference}(5) give $\Estar\ge E(q)-6.4\cdot10^{-27}\ge E_q^--6.4\cdot10^{-27}\ge e_-$.
\end{proof}

\begin{remark}[Dependencies]
The dependencies are acyclic. Proposition~\ref{prop:A} uses separation (Lemma~\ref{lem:sep}), the cover (Theorem~\ref{thm:cover}), the exclusions (Section~\ref{sec:exclusions}) and the full-cell certificates (Section~\ref{sec:cells}). Every exclusion is a statement of the form ``$E>\Ecap$ on an explicit closed set of labelled inner products''; no exclusion uses stationarity or minimality. Proposition~\ref{prop:B} uses the reference data and the collar certificate, and Proposition~\ref{prop:C} the reference data and the coercivity certificate. The minimizer enters only through Lemma~\ref{lem:gmin}, and no numerically computed stationary point is used.
\end{remark}

\begin{remark}[Why a radial bound]
Proposition~\ref{prop:B} needs a lower bound for $E(X)-E(q)$ on the whole registered ball that is positive except very close to $q$. We use the radial form $m|v|^2-g|v|$, with $m=1/256$ and $g=10^{-14}$, in tangent coordinates $v$ (Theorem~\ref{thm:collar}). The linear term accounts for the fact that $q$ is not exactly critical, and there is no constant term; hence $E(X)\le E(q)$ forces $|v|\le g/m=2.56\cdot10^{-12}$ directly, without an intermediate radius. The radius $10^{-6}$ of Proposition~\ref{prop:C} is then reached with a margin of more than five orders of magnitude.
\end{remark}

\section{Typed three-point bounds}\label{sec:typed}

Every lower bound for the energy on a cell or on the domain of a pattern in this paper (Sections~\ref{sec:exclusions} and~\ref{sec:cells}) is an instance of one theorem (Theorem~\ref{thm:TT}). It is a three-point semidefinite bound in the sense of Bachoc and Vallentin~\cite{BachocVallentin2008} and de~Laat~\cite{deLaat2020}, with two changes that suit cells: the points are labelled and grouped into classes, so that each pair of classes carries its own interval of inner products and its own polynomial; and positivity is expressed through explicit Gram matrices of rooted circle kernels, so that no table of spherical harmonics is needed.

\subsection{Circle kernels}
Fix a root $e\in\Sph$. For $y,y'\in\Sph$ put $u=\ip ey$, $v=\ip e{y'}$,
\[
 A=\ip y{y'}-uv,\qquad W=(1-u^2)(1-v^2),
\]
and define polynomials $R_k=R_k(u,v,\ip y{y'})$ by
\[
 R_0=1,\qquad R_1=A,\qquad R_{k+1}=2AR_k-WR_{k-1}.
\]

\begin{lemma}[Circle kernels are positive]\label{lem:circle}
For every root $e$ and points $y_1,\dots,y_M\in\Sph$, the matrix $[R_k(y_j,y_l)]_{j,l=1}^M$ is positive semidefinite for every $k\ge0$.
\end{lemma}

\begin{proof}
Write $y_j=u_je+a_j$ with $a_j\perp e$, and identify $e^\perp$ with $\mathbb C$, so that $a_j$ becomes a complex number $z_j$. Then $A=\operatorname{Re}(z_j\bar z_l)$ and $W=|z_j|^2|z_l|^2$. If $z_j\bar z_l=\rho e^{i\phi}$, the recursion is the Chebyshev recursion for $\rho^k\cos k\phi$, so $R_k(y_j,y_l)=\operatorname{Re}\bigl((z_j\bar z_l)^k\bigr)=\ip{w_j}{w_l}$ for the real plane vectors $w_j=z_j^k$. A Gram matrix is positive semidefinite.
\end{proof}

The degenerate cases are covered: for $y_j=y_l\ne\pm e$ one has $A=1-u^2$ and $W=(1-u^2)^2$, so $R_k=(1-u^2)^k$; for $y_j=e$ one has $A=W=0$ and $R_k=[k=0]$.

\subsection{Certificates}
Let $X=(x_0,\dots,x_{12})\in\Conf$. A \emph{typed three-point certificate} of degree $D=2d$ consists of the following data, all rational.
\begin{itemize}
\item A class map $c:\{0,\dots,12\}\to\mathcal C$. The type of a pair is the unordered pair of classes, the type of a triple the multiset of three classes.
\item For each pair type $\pi$: a closed interval $I_\pi\subset[-1,1)$, a polynomial $K_\pi$ of degree at most $D$, and a penalty $P_\pi$, which is either $0$ or, for singleton classes only, $P_\pi(t)=c_0(t-\tau^0_\pi)^2$ with $c_0>0$.
\item For each root class $r$ and $k=0,\dots,d$: a symmetric matrix $F_{r,k}$ indexed by pairs $(\gamma,a)$ with $\gamma\in\mathcal C$ and $0\le a\le d-k$.
\item For each triple type $T$: a polynomial $\sigma_T(x,y,z)$ of degree at most $D$, given as
\[
 \sigma_T=s_\emptyset+\sum_{m=0}^2g_m s_m+\sum_{m<m'}g_mg_{m'}s_{mm'}+\Delta\,s_\Delta,
\]
where each of $s_\emptyset,s_0,s_1,s_2,s_{01},s_{02},s_{12},s_\Delta$ is a finite sum of terms $\mathbf m^{\mathsf T}G\mathbf m$, each with its own vector of monomials $\mathbf m$ and its own symmetric matrix $G$, and the degree of each multiplier times $\mathbf m^{\mathsf T}G\mathbf m$ is at most $D$; $g_m=(x_m-\ell_m)(h_m-x_m)$ for the intervals $[\ell_m,h_m]$ of the three slots; and $\Delta=1-x^2-y^2-z^2+2xyz$. This is a Putinar-type representation~\cite{Putinar1993,Lasserre2001} of a polynomial that is non-negative on the set of feasible triples.
\item A rational number $B$.
\end{itemize}
For a root $i$ and points $j,l$ write $R_k(i;j,l)$ for the circle kernel with $e=x_i$, $y=x_j$, $y'=x_l$, and for $0\le k\le d$ let $p^{(i,k)}_j\in\R^{\mathcal C\times\{0,\dots,d-k\}}$ have entries $(p^{(i,k)}_j)_{(\gamma,a)}=t_{ij}^a\,[c(j)=\gamma]$, with $t_{ii}=1$. Define
\[
 \Kern(X)=\sum_{r\in\mathcal C}\sum_{k=0}^{d}\ \sum_{i:\,c(i)=r}\ \sum_{j,l=0}^{12}R_k(i;j,l)\,\bigl(p^{(i,k)}_j\bigr)^{\mathsf T}F_{r,k}\,p^{(i,k)}_l ,
\]
where $j$ and $l$ run over \emph{all} indices, including $i$ and $j=l$. By the degenerate cases above, $\Kern$ is a polynomial in the $78$ inner products: a constant, plus a sum of pair polynomials, plus a sum of polynomials in the three inner products of each triple.

\begin{theorem}[Typed three-point bound]\label{thm:TT}
Suppose that
\begin{enumerate}
\item[(I)] the polynomial identity
\[
 \sum_{i<j}K_{\pi(ij)}(t_{ij})-B=\Kern+\sum_{i<j<l}\sigma_{T(ijl)}(t_{ij},t_{il},t_{jl})
\]
holds in the polynomial ring in the $78$ variables $t_{ij}$, where the slots of $\sigma_T$ are taken in a fixed canonical order of each triple;
\item[(P)] every $F_{r,k}$ and every Gram matrix $G$ in the representations of the $\sigma_T$ is positive semidefinite;
\item[(S)] $K_\pi(t)+P_\pi(t)\le f(t)$ for all $t\in I_\pi$, for every pair type $\pi$.
\end{enumerate}
Then every $X\in\Conf$ with $t_{ij}\in I_{\pi(ij)}$ for all $i<j$ satisfies
\[
 E(X)\ge B+\sum_{i<j}P_{\pi(ij)}(t_{ij}).
\]
In particular, if there is no penalty and $B>\Ecap$, then no configuration in the cell has energy at most $\Ecap$; if the classes are singletons and $P_{ij}(t)=c_0(t-\tau^0_{ij})^2$ for every one of the $78$ pairs, with one common $c_0>0$, then every configuration in the cell with $E(X)\le\Ecap$ satisfies $\|t(X)-\tau^0\|^2\le(\Ecap-B)/c_0$.
\end{theorem}

\begin{proof}
\emph{$\Kern(X)\ge0$ for every configuration.} Fix $r$, $k$ and a root $i$ with $c(i)=r$. The matrix $[R_k(i;j,l)]_{j,l}$ is positive semidefinite by Lemma~\ref{lem:circle}, and so is $[(p^{(i,k)}_j)^{\mathsf T}F_{r,k}\,p^{(i,k)}_l]_{j,l}=VF_{r,k}V^{\mathsf T}$, where $V$ is the $13\times|\mathcal C|(d-k+1)$ matrix with rows $(p^{(i,k)}_j)^{\mathsf T}$. By the Schur product theorem their entrywise product is positive semidefinite, and the sum of all entries of a positive semidefinite matrix is $\mathbf 1^{\mathsf T}M\mathbf1\ge0$. Summing over $r,k,i$ gives $\Kern(X)\ge0$.

\emph{$\sigma_T\ge0$ on every triple of the cell.} For a triple $i<j<l$, the slot values $(t_{ij},t_{il},t_{jl})$ lie in the product of the slot intervals, so each $g_m\ge0$; and $\Delta(t_{ij},t_{il},t_{jl})$ is the Gram determinant of $x_i,x_j,x_l$, hence non-negative. Each term $\mathbf m^{\mathsf T}G\mathbf m$ is non-negative because $G\succeq0$. So $\sigma_T\ge0$.

By (I), $\sum_{i<j}K_{\pi(ij)}(t_{ij})\ge B$. By (S), $f(t_{ij})\ge K_{\pi(ij)}(t_{ij})+P_{\pi(ij)}(t_{ij})$ for every pair, and summing gives the claim. The two consequences are immediate.
\end{proof}

\begin{remark}\label{rem:TTnotes}
(a) The cell enters only through $\sigma_T\ge0$ and (S); $\Kern\ge0$ holds everywhere. (b) The number of points enters only through the expansion of (I) over the actual labelled pairs and triples; when several points share a class, no symmetry or exchangeability of the configuration is assumed, because the checker expands the identity over all $286$ labelled triples. (c) Theorem~\ref{thm:TT} applies to every configuration of distinct points with the prescribed inner products; it does not use any upper bound on the energy, and no minimizer is involved.
\end{remark}

\subsection{What the checker verifies}\label{sec:typedcheck}
A certificate is a file of integers and dyadic or general rationals. The external checker (Appendix~\ref{sec:verification}) verifies the hypotheses of Theorem~\ref{thm:TT} as follows.
\begin{enumerate}
\item \emph{Domain.} The cell intervals are computed from the pattern and its labelling (or the full cell), not read from the certificate, and compared with the certificate's intervals; for transported certificates the containment of every one of the $78$ labelled intervals is checked exactly.
\item \emph{Positivity (P).} Every block $F_{r,k}$ and every Putinar Gram matrix is factored as $LDL^{\mathsf T}$ in exact rational arithmetic; every pivot must be strictly positive, so every block is positive definite. Symmetry is checked exactly.
\item \emph{Identity (I).} The polynomial $\Kern$ is expanded exactly from the blocks, including the pure-power and constant contributions of the triple terms, and (I) is checked coefficient by coefficient. Because every term depends on at most one triple of variables, (I) is equivalent to a finite list of coefficient equations: one for each mixed monomial of each triple, one for each pure power $t_{ij}^a$ ($a\ge1$) of each pair, and one for the constant term. The bound $B$ is recomputed from the constant equation.
\item \emph{Sign condition (S).} Each interval $I_\pi$ is covered by stored closed leaves $[\alpha,\beta]$, each with a dyadic $s>0$. With $t_0=1-s^2/2$, the cubic minorant $T_3(\cdot;t_0)$ of Lemma~\ref{lem:cubic} satisfies $T_3\le f$ on $[-1,1)$. The checker computes the Bernstein coefficients of $T_3-K_\pi-P_\pi$ on $[\alpha,\beta]$ exactly and requires all of them to be non-negative, which gives $K_\pi+P_\pi\le T_3\le f$ there. A degenerate leaf $[\alpha,\alpha]$ is checked by evaluation.
\item \emph{Verdict.} An exclusion is accepted if and only if the recomputed $B$ satisfies $B>\Ecap$ exactly.
\end{enumerate}
The certificates are computed by solving a semidefinite program in floating point, with every block bounded below by a small multiple of the identity, rounding the solution to rationals, and restoring the identity (I) exactly by solving for the pure-power coefficients of the $K_\pi$ and adjusting the constant block.

In the formal proof the same hypotheses are checked in a form suited to the Lean kernel (Section~\ref{sec:lean}). The Lean checker reads the cell intervals from the certificate and verifies that they contain the intervals of the domain. A certificate with pattern or occupancy classes is first rewritten in singleton form: the class blocks are pulled back to labelled rows, with a positive diagonal perturbation on non-root rows belonging to nonsingleton classes. Compensating changes to the pair polynomials decrease $B$ by less than $2\cdot10^{-6}$, possibly by zero. Positive definiteness is then checked by integer Cholesky witnesses, and the identity (I) by one bounded Kronecker evaluation for each pair and triple identity, together with the constant equation. The bounds $B$ and margins reported in this paper are those of the formally checked certificates.

\subsection{Classes used in this paper}
Three kinds of class maps occur.
\begin{itemize}
\item \emph{Singleton classes} (each point its own class): full cells, the pieces of the candidate cell, and the central recognition piece.
\item \emph{Pattern classes}: for the exclusion of a pattern on $k$ points, the $k$ pattern points are singleton classes and the $13-k$ remaining points form one class, whose pairs with the pattern points and with each other have the interval $[-1,\tone]$.
\item \emph{Occupancy classes}: the remaining points are split into several classes according to their relation to the pattern points (Section~\ref{sec:occupancy}).
\end{itemize}

\section{Separation and the pattern cover}\label{sec:cover}

\subsection{Separation}\label{sec:sep}
Low energy keeps every pair of points apart. Let $P_n$ denote the Legendre polynomials.

\begin{lemma}[Separation]\label{lem:sep}
Let $X\in\Conf$. If $\max_{i<j}t_{ij}\ge\tone=25/32$, then $E(X)>E_{\mathrm{sep}}:=588532307/10^7>\Ecap$. Consequently, $E(X)\le\Ecap$ implies $t_{ij}<25/32$ for all $i<j$.
\end{lemma}

\begin{proof}
The certificate consists of a polynomial $h=\sum_{n=0}^{16}h_nP_n$ with dyadic coefficients, a cut $t_2=524213/524288$, and a margin $m=9996983/2^{30}$. Put
\[
 B_{\mathrm{LP}}=\frac{13^2h_0-13\,h(1)}{2}=\frac{4134682856450575}{2^{46}}\approx58.7573773,
\]
and
\[
 S=E_{\mathrm{sep}}-B_{\mathrm{LP}}+m\approx0.1051637>0 .
\]
The checker verifies exactly that (i) $h_n\ge0$ for $1\le n\le16$; (ii) $h\le f$ on $[-1,\tone]$; (iii) $h+S\le f$ on $[\tone,t_2]$; (iv) $1-E_{\mathrm{sep}}^2(2-2t_2)>0$, i.e.\ $f(t_2)>E_{\mathrm{sep}}$; and (v) $S\ge0$. Items (ii) and (iii) are checked on closed leaves with the Bernstein and cubic-minorant method of Section~\ref{sec:typedcheck}.

If some $t_{ij}>t_2$, then $E(X)\ge f(t_{ij})>f(t_2)>E_{\mathrm{sep}}$, since all terms of $E$ are positive and $f$ is increasing. Otherwise every $t_{ij}\in[-1,t_2]$, where $h\le f$ by (ii), (iii) and (v). By the addition theorem each matrix $[P_n(t_{ij})]_{i,j=0}^{12}$ (diagonal included) is positive semidefinite, so $\sum_{i,j}h(t_{ij})\ge h_0\cdot13^2$ by (i), that is, $\sum_{i<j}h(t_{ij})\ge B_{\mathrm{LP}}$. If some pair has $t_{ij}\ge\tone$, it contributes $f-h\ge S$ by (iii), and all other pairs contribute $f-h\ge0$. Hence $E(X)\ge B_{\mathrm{LP}}+S=E_{\mathrm{sep}}+m>E_{\mathrm{sep}}$. Finally $E_{\mathrm{sep}}=58.8532307>\Ecap$.
\end{proof}

\subsection{Extension of patterns}
Recall from Section~\ref{sec:patterns} that a tuple $(y_0,\dots,y_{k-1})$ has the pattern $g$ if its inner products lie in $[\theta,\tone]$ on edges and in $[-1,\theta]$ on non-edges. For a pattern $g$ on $\{0,\dots,k-1\}$ and $S\subseteq\{0,\dots,k-1\}$, let $g+S$ be the pattern on $\{0,\dots,k\}$ obtained by adding a vertex $k$ adjacent exactly to $S$.

\begin{lemma}[One more point]\label{lem:extend}
Let $(y_0,\dots,y_k)$ be unit vectors with all inner products $<\tone$, and suppose $(y_0,\dots,y_{k-1})$ has $g$. Put $S=\{a<k:\ip{y_a}{y_k}\ge\theta\}$. Then $(y_0,\dots,y_k)$ has $g+S$.
\end{lemma}

\begin{proof}
Old pairs are unchanged. For $a\in S$, $\theta\le\ip{y_a}{y_k}<\tone$; for $a\notin S$, $\ip{y_a}{y_k}<\theta$.
\end{proof}

A pair at exactly $\theta$ is put into $S$ by this rule; since it also satisfies the non-edge condition, and since the cover below has a row for every $S$, no other tie convention is needed.

\subsection{The cover tree}
A pattern $X$ on $k$ vertices is \emph{forbidden} if it comes with a proof of the following statement, its \emph{exclusion}:
\begin{equation}\label{eq:excl}
 \text{every } Y\in\Conf \text{ that has } X \text{ at } (0,\dots,k-1) \text{ and satisfies } t_{ij}\le\tone \text{ for all } i<j \text{ has } E(Y)>\Ecap .
\end{equation}
The set $D_X$ of such $Y$ is the \emph{exclusion domain}: pattern intervals on the $k$ pattern points, and the interval $[-1,\tone]$ on every pair that involves one of the $13-k$ \emph{free} points. The free points are otherwise arbitrary.

\begin{definition}[Cover tree]\label{def:tree}
A \emph{cover tree} consists of finite lists $\mathcal L_0,\dots,\mathcal L_{13}$ of labelled patterns, with $\mathcal L_0=\{\emptyset\}$ and $\mathcal L_k$ consisting of patterns on $k$ vertices, a finite list $\mathcal F$ of forbidden patterns, and, for every $k\le12$ and every $g\in\mathcal L_k$, a decision tree that partitions the cube $\{0,1\}^k$ of subsets $S\subseteq\{0,\dots,k-1\}$ into subcubes, each labelled by one of the following.
\begin{itemize}
\item \emph{Keep} (the subcube is a single $S$): an index $r$ and a bijection $\pi$ of $\{0,\dots,k\}$ such that $ab\in g+S\iff\pi(a)\pi(b)\in\mathcal L_{k+1}[r]$ for all $a,b$.
\item \emph{Forbid}: a forbidden pattern $X\in\mathcal F$, a vertex $u$ of $X$, and an injective map $\psi:V(X)\setminus\{u\}\to\{0,\dots,k-1\}$ that is an \emph{induced} embedding of $X-u$ into $g$ (edges to edges and non-edges to non-edges), whose image coordinates are fixed on the subcube, with $\psi(w)\in S\iff uw\in X$ for every $w\ne u$ and every $S$ in the subcube.
\end{itemize}
\end{definition}

In the forbid case, $u\mapsto k$, $w\mapsto\psi(w)$ is an induced embedding of $X$ into $g+S$ for every $S$ in the subcube. The embedding must be induced, because patterns constrain non-edges as well as edges.

\begin{theorem}[Pattern cover]\label{thm:cover}
Let a cover tree be given in which every forbidden pattern satisfies~\eqref{eq:excl}, let $M=|\mathcal L_{13}|$, and let $C(G_1),\dots,C(G_M)$ be the full cells of the patterns of $\mathcal L_{13}$. Then for every $Y\in\Conf$ with $E(Y)\le\Ecap$ there are $\sigma\in\Sym_{13}$ and $m$ with $Y_\sigma\in C(G_m)$.
\end{theorem}

\begin{proof}
Fix $Y$. By Lemma~\ref{lem:sep}, $t_{ij}(Y)<\tone$ for all pairs. We prove by induction on $k$ the statement $I_k$: there are an injective $\tau_k:\{0,\dots,k-1\}\to\{0,\dots,12\}$ and $g\in\mathcal L_k$ such that $Y$ has $g$ at $\tau_k$. $I_0$ holds trivially. Let $k\le12$ and let $I_k$ hold with $\tau_k$ and $g$. Choose $j\notin\tau_k(\{0..k-1\})$, put $y_a=Y_{\tau_k(a)}$ for $a<k$ and $y_k=Y_j$, extend $\tau_k$ by $k\mapsto j$, and let $S=\{a<k:\ip{y_a}{y_k}\ge\theta\}$. By Lemma~\ref{lem:extend}, $Y$ has $g+S$ at the extended map. Let $Q$ be the subcube containing $S$.

If $Q$ is a forbid leaf with $(X,u,\psi)$, define $\varphi(w)=\tau_k(\psi(w))$ for $w\ne u$ and $\varphi(u)=j$. For pairs inside $X-u$, the embedding $\psi$ is induced and $Y$ has $g$ at $\tau_k$, so each inner product lies in the interval prescribed by $X$. For pairs $\{u,w\}$, $uw\in X\iff\psi(w)\in S\iff\ip{y_{\psi(w)}}{y_k}\ge\theta$, so the inner product lies in $[\theta,\tone)$ for edges and in $[-1,\theta)$ for non-edges. Hence $Y$ has $X$ at $\varphi$. Extending $\varphi$ to a permutation $\rho$, $Y_\rho$ has $X$ at $(0,\dots,|V(X)|-1)$, all its inner products are $<\tone$, and $E(Y_\rho)=E(Y)\le\Ecap$, contradicting~\eqref{eq:excl}. So $Q$ is a keep leaf with $(r,\pi)$. Then $Y$ has $\mathcal L_{k+1}[r]$ at $\tau_{k+1}=(\text{extended }\tau_k)\circ\pi^{-1}$, because $\pi$ transports adjacency. This proves $I_{k+1}$.

For $k=13$, $\tau_{13}$ is a bijection $\sigma$ and $Y$ has $G_m=\mathcal L_{13}[m]$ at $\sigma$, that is, $Y_\sigma\in C(G_m)$.
\end{proof}

\begin{remark}
No canonical form, no completeness of a numerical search and no optimization result is used: the proof uses only the stored bijections and embeddings, which the checker verifies. Every one of the $2^k$ subsets $S$ is covered by exactly one leaf of the decision tree, so ties need no special treatment.
\end{remark}

\subsection{The cover used in the proof}\label{sec:thecover}
The cover tree of the proof has $30$ forbidden patterns, on $5$ to $7$ vertices (Table~\ref{tab:patterns}), and level sizes
\[
 |\mathcal L_k|=1,1,2,4,11,28,89,297,991,2754,5200,4837,1767,191\qquad(k=0,\dots,13).
\]
It encodes $2.418\cdot10^7$ pairs $(g,S)$ in decision trees with $3{,}223{,}776$ nodes in total: $1{,}603{,}897$ branch nodes, $1{,}426{,}776$ forbid leaves and $193{,}103$ keep leaves. In the source archive the forbid leaves are backed by $1{,}203{,}502$ distinct stored forbid witnesses $(X,u,\psi)$, each stored once per parent pattern with the subcube it covers. Every one of the $30$ forbidden patterns occurs at some forbid leaf. One of the $191$ final patterns is the contact pattern of the reference configuration $q$; we call its full cell the \emph{candidate cell} $C_0$. The others are the $190$ \emph{non-candidate cells}. (The final patterns are pairwise non-isomorphic, but the proof does not use this.)

\begin{certificate}[Cover tree]\label{cert:cover}
The stored data form a cover tree in the sense of Definition~\ref{def:tree}. Its list of forbidden patterns coincides, as labelled graphs, with the list of the $30$ patterns whose exclusions are proved in Section~\ref{sec:exclusions}, and each of the $191$ final patterns is bound by an explicit isomorphism to exactly one full cell whose certificate is checked in Section~\ref{sec:cells}.
\end{certificate}

The checker re-derives every child pattern $g+S$, enumerates the decision trees and checks that their leaves partition $\{0,1\}^k$, verifies every keep bijection and every induced embedding (in both directions: edges to edges and non-edges to non-edges), checks the binding of the final patterns, and checks that the forbidden list equals the certified list by comparing the labelled adjacency of every entry. All inputs are pinned by SHA-256 hashes (Appendix~\ref{sec:verification}).

\subsection{Choosing what to forbid}
Theorem~\ref{thm:cover} holds for any cover tree, and the choice of which partial patterns to forbid affects only the cost of the certificates, never the validity of the proof. The forbidden list was chosen with the help of numerical estimates of the minimum of $E$ over pattern domains. After selecting the forbidden list, enumeration retained the extensions not pruned by induced embeddings of forbidden patterns. Two effects compete. A small forbidden pattern removes all of its extensions at once, but its exclusion~\eqref{eq:excl} must hold for every placement of its free points, which needs a strong certificate when the pattern's constrained minimum is close to $\Estar$. A kept pattern produces full cells, on which every inner product is confined to an interval; for $182$ of the $190$ non-candidate full cells, certificates of degree $6$ suffice, with margins of at least $0.0136$. The cover used here forbids those partial patterns whose exclusion is affordable and lets the others grow to full cells. A pattern contained in the contact pattern of the minimizer cannot be forbidden, since the minimizer violates~\eqref{eq:excl}; this gives a cheap consistency check for every forbidden pattern.

\section{Exclusion of the forbidden patterns}\label{sec:exclusions}

We prove the exclusion~\eqref{eq:excl} for each of the $30$ forbidden patterns $X_1,\dots,X_{30}$ listed in Table~\ref{tab:patterns} (Appendix~\ref{app:patterns}). Three methods are used: a single certificate ($20$ patterns), an occupancy split ($9$ patterns), and a refinement graph ($1$ pattern). In all cases the statement proved is~\eqref{eq:excl} on the whole $13$-point configuration, with every pair that involves a free point constrained only by $[-1,\tone]$. The refinement graph also uses the following elementary lemma.

\subsection{A star lemma}\label{sec:geo}
\begin{lemma}[No induced $K_{1,5}$]\label{lem:geo}
There are no unit vectors $x,y_1,\dots,y_5$ with $\theta\le\ip x{y_i}<1$ for all $i$ and $\ip{y_i}{y_j}\le\theta$ for all $i\ne j$. In particular the induced star $K_{1,5}$ has an empty domain.
\end{lemma}

\begin{proof}
Let $x,y_1,\dots,y_n$ be such vectors. Write $y_i=a_ix+b_iu_i$ with $a_i=\ip x{y_i}\in[\theta,1)$, $b_i=\sqrt{1-a_i^2}>0$ and $u_i$ a unit vector in the plane $x^\perp$, and put $c_{ij}=\ip{u_i}{u_j}=(\ip{y_i}{y_j}-a_ia_j)/(b_ib_j)$.

\emph{Off-diagonal bound.} For $i\ne j$ we claim $c_{ij}\le1/8$. If $\ip{y_i}{y_j}\le a_ia_j$ then $c_{ij}\le0$. Otherwise $0<\ip{y_i}{y_j}-a_ia_j\le\theta-a_ia_j$, and the identity
\[
 \theta^2(1-a_i^2)(1-a_j^2)-(1-\theta^2)\bigl(\theta^2-a_i^2a_j^2\bigr)=(a_i^2-\theta^2)(a_j^2-\theta^2)\ \ge0
\]
gives $(1-\theta^2)(\theta-a_ia_j)^2\le(1-\theta^2)(\theta-a_ia_j)(\theta+a_ia_j)\le\theta^2b_i^2b_j^2$. Hence $c_{ij}\le\theta/\sqrt{1-\theta^2}<1/8$.

\emph{Circle positivity.} The $u_i$ are unit vectors in a plane; writing them as $e^{\mathrm i\phi_i}$, we have $c_{ij}=\cos(\phi_i-\phi_j)$ and $2c_{ij}^2-1=\cos(2(\phi_i-\phi_j))$, so
\[
 \sum_{i,j}c_{ij}=\Bigl|\sum_ie^{\mathrm i\phi_i}\Bigr|^2\ge0,\qquad\sum_{i,j}(2c_{ij}^2-1)=\Bigl|\sum_ie^{2\mathrm i\phi_i}\Bigr|^2\ge0 .
\]
\emph{Linear programming bound.} Let $g(c)=1+\frac73c+\frac43(2c^2-1)=\frac13(8c-1)(c+1)$. Then $g\le0$ on $[-1,\frac18]$ and $g(1)=\frac{14}3$. Summing over all ordered pairs, the two positivity relations give $\sum_{i,j}g(c_{ij})\ge n^2$, while the diagonal contributes $\frac{14}3n$ and the off-diagonal terms are non-positive. Hence $n^2\le\frac{14}3n$, so $n\le4$.
\end{proof}

Only $a_i<1$ is used from the upper bound $\tone$. In the formal proof the lemma is proved in this form, without angles: the two positivity relations are the positive semidefiniteness of two rooted kernels on the circle.

\subsection{Single certificates}\label{sec:single}
Let $X$ be a pattern on $k$ vertices. Apply Theorem~\ref{thm:TT} with pattern classes: the $k$ pattern points are singleton classes, the $13-k$ free points form one class $\phi$, the pair intervals are those of $X$ on pattern pairs and $[-1,\tone]$ on every pair involving $\phi$, and there is no penalty. The domain of Theorem~\ref{thm:TT} is then exactly $D_X$, and $B>\Ecap$ gives~\eqref{eq:excl}. The pooled class carries one polynomial per class pair, so the bound holds for the worst arrangement of the free points; no exchangeability is assumed (Remark~\ref{rem:TTnotes}).

\begin{certificate}[Single exclusions]\label{cert:single}
For $20$ of the forbidden patterns, a typed three-point certificate with pattern classes of degree $D\in\{8,10,12\}$ ($13$ of degree $8$, five of degree $10$, two of degree $12$) passes the exact checker with $B>\Ecap$. The margins $B-\Ecap$ range from $2.94\cdot10^{-3}$ to $1.14$ (Table~\ref{tab:patterns}).
\end{certificate}

\subsection{Occupancy splits}\label{sec:occupancy}
When a single certificate is too weak, the reason is the pooled free class: one polynomial must serve every arrangement of the free points at once. We refine the domain by recording, for chosen pattern vertices, how many free points are in contact with them.

Fix a pattern $X$ on $k$ vertices and put $n=13-k$. Let $I(\mathsf E)=[\theta,\tone]$, $I(\mathsf N)=[-1,\theta]$ and $I(\mathsf U)=[-1,\tone]$.

\begin{definition}[Nodes]
A \emph{node} $\nu$ is a finite list of \emph{classes} $(m_c,s_c)$ with pairwise distinct \emph{masks} $m_c\in\{\mathsf E,\mathsf N,\mathsf U\}^k$ and sizes $s_c\ge1$ with $\sum_cs_c=n$. Give the free points of class $c$ a consecutive block $L_c$ of labels in $\{k,\dots,12\}$. The \emph{domain} $\Dom(\nu)$ is the set of $Y\in\Conf$ with
\begin{itemize}
\item $t_{ab}\in[\theta,\tone]$ or $[-1,\theta]$ for pattern pairs $a<b<k$, according to $X$;
\item $t_{if}\in I(m_c[i])$ for a pattern point $i<k$ and a free point $f\in L_c$;
\item $t_{ff'}\in[-1,\tone]$ for two free points.
\end{itemize}
The node $\nu$ \emph{occurs} in $Y\in\Conf$ if $Y_\rho\in\Dom(\nu)$ for some $\rho\in\Sym_{13}$.
\end{definition}

The \emph{root} is $\nu_0=(\mathsf U^k,n)$; its domain is $D_X$.

\begin{lemma}[Root]\label{lem:occA}
If $Y\in\Conf$ has $X$ at some injective $\varphi$ and all its inner products are at most $\tone$, then $\nu_0$ occurs in $Y$.
\end{lemma}

\begin{proof}
Extend $\varphi$ to a permutation $\rho$; then $Y_\rho\in D_X=\Dom(\nu_0)$.
\end{proof}

\begin{lemma}[Split]\label{lem:occB}
Let $\nu$ occur in $Y$ and let $p<k$. For each class $c$ with $m_c[p]=\mathsf U$ and each $j_c\in\{0,\dots,s_c\}$ let $\nu(p;(j_c)_c)$ be the node obtained by replacing class $c$ by a class of $j_c$ points with mask $m_c$ changed to $\mathsf E$ at $p$ and a class of $s_c-j_c$ points with mask changed to $\mathsf N$ at $p$ (empty classes omitted, classes with equal masks merged). Then $\nu(p;(j_c)_c)$ occurs in $Y$ for some choice of $(j_c)_c$.
\end{lemma}

\begin{proof}
Let $Y_\rho\in\Dom(\nu)$, and for each class $c$ with $m_c[p]=\mathsf U$ let $j_c$ be the number of $f\in L_c$ with $t_{pf}(Y_\rho)\ge\theta$. Permute the labels inside $L_c$ so that these points come first. For them $\theta\le t_{pf}\le\tone$, since $t_{pf}\in I(\mathsf U)$; for the others $t_{pf}<\theta$. All other intervals depend only on the masks and are unchanged. Merging two classes with equal masks is a further permutation of free labels that does not change any interval.
\end{proof}

Because the intervals are closed, a free point with $t_{pf}=\theta$ satisfies both $\mathsf E$ and $\mathsf N$; the number $j_c$ is an \emph{allocation} and not an exact degree, and no inequality treats it as exact.

\begin{lemma}[Relabelled coarsening]\label{lem:occC}
Let $\nu,\tau$ be nodes, $\sigma$ an automorphism of $X$, $\pi$ a bijection of $\{k,\dots,12\}$, and $\Phi=\sigma\sqcup\pi$. If $I_\nu(a,b)\subseteq I_\tau(\Phi a,\Phi b)$ for all $78$ pairs $a<b$, where $I_\nu,I_\tau$ are the labelled intervals of the two domains, then every occurrence of $\nu$ is an occurrence of $\tau$.
\end{lemma}

\begin{proof}
If $Y'\in\Dom(\nu)$, define $Y''$ by $y''_{\Phi(a)}=y'_a$. Then $t''_{\Phi a\,\Phi b}=t'_{ab}\in I_\nu(a,b)\subseteq I_\tau(\Phi a,\Phi b)$, so $Y''\in\Dom(\tau)$, and $Y''$ is a relabelling of $Y'$.
\end{proof}

The explicit bijection $\pi$ of the free labels cannot be dropped: a domain is in general \emph{not} contained in the domain of the node obtained by forgetting some mask coordinates without relabelling the free points.

\begin{theorem}[Occupancy cover]\label{thm:occ}
Let $X$ be a pattern on $k\le12$ vertices. Suppose a finite tree of nodes is given with root $\nu_0$ in which
\begin{enumerate}
\item every internal node $\nu$ is split at some vertex $p$, and its children are exactly the nodes $\nu(p;(j_c)_c)$ for all choices of $(j_c)_c$;
\item every leaf $\nu$ carries a witness $(\sigma,\pi)$ and an \emph{obligation} node $\tau$ satisfying the hypothesis of Lemma~\ref{lem:occC};
\item every obligation $\tau$ has a typed three-point certificate (Theorem~\ref{thm:TT}) on $\Dom(\tau)$ with $B>\Ecap$.
\end{enumerate}
Then $X$ satisfies the exclusion~\eqref{eq:excl}.
\end{theorem}

\begin{proof}
Let $Y\in D_X$ with $E(Y)\le\Ecap$. By Lemma~\ref{lem:occA} the root occurs in $Y$. By Lemma~\ref{lem:occB}, applied at each internal node, some leaf $\nu$ occurs in $Y$; by Lemma~\ref{lem:occC} its obligation $\tau$ occurs, so $Y_\rho\in\Dom(\tau)$ for some $\rho$. The certificate gives $E(Y)=E(Y_\rho)\ge B>\Ecap$, a contradiction.
\end{proof}

The certificate for an obligation uses \emph{occupancy classes}: the pattern points are singletons and each free class of $\tau$ is a class. The checkers re-derive the root and every child of every split, verify for every leaf that $\sigma$ is an automorphism of $X$, that $\pi$ is a bijection, and the $78$ interval containments, and check the certificate of every obligation. The external checker rebuilds the $78$ labelled intervals of $\Dom(\tau)$ from the pattern and the node alone, rejects unused records, and binds every certificate file by its SHA-256 hash; the Lean checker reads the intervals stored with the certificate and verifies that they contain those of $\Dom(\tau)$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,
  v/.style={circle,draw=okBlue,fill=white,line width=.6pt,inner sep=1pt,minimum size=4.6mm,font=\scriptsize},
  nd/.style={draw=black!60,fill=black!4,rounded corners=2pt,inner sep=2.5pt,font=\scriptsize,align=center},
  ok/.style={draw=okGreen,fill=okGreen!8,rounded corners=2pt,inner sep=2.5pt,font=\scriptsize,align=center},
  arr/.style={-{Stealth[length=1.6mm]},black!60,line width=.5pt}]
\definecolor{okBlue}{HTML}{0072B2}\definecolor{okGreen}{HTML}{009E73}\definecolor{okVerm}{HTML}{D55E00}
\begin{scope}[xshift=-0.3cm]
\node[v,draw=okVerm] (p0) at (0,0) {0};
\node[v] (p2) at (-0.9,1.5) {2}; \node[v] (p3) at (-1.5,0.7) {3}; \node[v] (p4) at (-0.4,0.8) {4};
\node[v] (p1) at (0.9,1.5) {1}; \node[v] (p5) at (1.5,0.7) {5}; \node[v] (p6) at (0.4,0.8) {6};
\draw[black!70,line width=.6pt] (p2)--(p3)--(p4)--(p2) (p1)--(p5)--(p6)--(p1);
\node[font=\scriptsize,align=center] at (0,-0.8) {pattern $X$ ($k=7$),\\ $6$ free points};
\end{scope}
\begin{scope}[xshift=7.2cm,yshift=1.4cm]
\node[nd] (r) at (0,0) {$\mathsf{U}^7\!:\!6$\\[-1pt] all free points undecided};
\foreach \j/\m/\dg [count=\c from 0] in {0/1.004/8,1/0.518/8,2/0.166/8,3/0.00158/8,4/0.0104/10,5/0.0439/8,6/0.258/8}{
  \node[ok] (c\c) at ({(\c-3)*1.32},-1.9) {$j=\j$\\[-1pt] $D=\dg$\\[-1pt] $+\m$};
  \draw[arr] (r.south) -- (c\c.north);
}
\node[font=\scriptsize,align=center] at (0,-3.05) {child $j$: $j$ free points in contact with vertex $0$ ($\mathsf E$), $6-j$ not ($\mathsf N$);\\ lower line: certified margin $B-\Ecap$};
\end{scope}
\end{tikzpicture}
\caption{An occupancy split. The forbidden pattern $X_{24}$ on $7$ vertices consists of two contact triangles and an isolated vertex $0$. Splitting the $6$ free points by the number $j$ of them in contact with vertex $0$ gives seven children, each excluded by its own certificate (six of degree $8$, one of degree $10$). The children with $j=0$ or $j=6$ are far from any low-energy geometry and have large margins; the hardest child, $j=3$, still has a margin exceeding $1.58\cdot10^{-3}$.}\label{fig:occupancy}
\end{figure}

\begin{certificate}[Occupancy exclusions]\label{cert:occ}
For $9$ of the forbidden patterns, a tree as in Theorem~\ref{thm:occ} passes the cover checker, with $1$ to $6$ splits per tree, $7$ to $150$ leaves per tree ($518$ in total), and $262$ obligations in total ($24$ of degree $6$, $193$ of degree $8$, $45$ of degree $10$). The smallest margin of an obligation in each tree ranges from $2.16\cdot10^{-4}$ to $8.52\cdot10^{-3}$ (Table~\ref{tab:patterns}).
\end{certificate}

Figure~\ref{fig:occupancy} shows the smallest tree. In the larger trees the splits are made at several vertices in turn; a child that is close to the bound is split again rather than certified at high degree.

\subsection{Refinement by an extra pattern vertex}\label{sec:refine}
The smallest forbidden pattern, five points with pairwise inner products at most $1/10$, is handled by growing the pattern instead of splitting the free points.

\begin{lemma}[Refinement]\label{lem:refine}
Let $X$ be a pattern on $k\le12$ vertices. Suppose that for every $S\subseteq\{0,\dots,k-1\}$ the pattern $X+S$ either satisfies~\eqref{eq:excl} or contains an induced copy of a pattern that satisfies~\eqref{eq:excl}. Then $X$ satisfies~\eqref{eq:excl}.
\end{lemma}

\begin{proof}
Let $Y\in D_X$ with $E(Y)\le\Ecap$. By Lemma~\ref{lem:sep} all inner products are below $\tone$. Since $k\le12$ there is a free point; after relabelling it is the point $k$. With $S=\{a<k:t_{ak}\ge\theta\}$, Lemma~\ref{lem:extend} shows that $Y$ has $X+S$ at $(0,\dots,k)$. If $X+S$ satisfies~\eqref{eq:excl}, this contradicts $E(Y)\le\Ecap$. If $X+S$ contains an induced copy of a pattern $X'$ satisfying~\eqref{eq:excl}, then $Y$ has $X'$ at an injective map, and after relabelling $Y\in D_{X'}$, again a contradiction.
\end{proof}

Applied recursively, the lemma gives a finite directed acyclic graph of patterns: each node lists all $2^k$ sets $S$, and each row is either closed by its own certificate, or pruned by an induced copy of a pattern whose exclusion is proved independently (a single-certificate pattern, or the star $K_{1,5}$ of Lemma~\ref{lem:geo}), or refined further.

\begin{certificate}[Refinement exclusion]\label{cert:refine}
For the five-point pattern with no edges, a refinement graph with $14$ nodes and $1{,}952$ rows passes the refinement checker. Of the rows, $91$ are refined further, $61$ are pruned by an induced copy of the star $K_{1,5}$ (Lemma~\ref{lem:geo}), and the others are closed by $45$ typed certificates with pattern classes ($23$ of degree $8$, $22$ of degree $10$) on patterns with $6$ to $9$ vertices, with smallest margin $1.11\cdot10^{-3}$, or by induced copies of $7$ of the single-certificate patterns of Certified fact~\ref{cert:single}, none of which depends on this one.
\end{certificate}

Certified facts~\ref{cert:single}, \ref{cert:occ} and~\ref{cert:refine} cover all $30$ forbidden patterns, and the dependencies are acyclic: Lemma~\ref{lem:geo} is self-contained; the single certificates depend only on Theorem~\ref{thm:TT} and Lemma~\ref{lem:sep}; the occupancy trees on these and on their own certificates; the refinement graph on these, on Lemma~\ref{lem:geo} and on seven single exclusions.

\section{The full cells}\label{sec:cells}

By Theorem~\ref{thm:cover}, Certified fact~\ref{cert:cover} and Section~\ref{sec:exclusions}, every $Y\in\Conf$ with $E(Y)\le\Ecap$ has a relabelling in one of the $191$ full cells. We exclude the $190$ non-candidate cells and prove Proposition~\ref{prop:A} on the candidate cell.

\subsection{Transport of labels}
A certificate is stated for one labelled cell. To use it on another labelled cell we need only a permutation and a containment check.

\begin{lemma}[Transport]\label{lem:transport}
Let $I=(I_{ab})$ and $J=(J_{ab})$ be cells and $\mu\in\Sym_{13}$ with $I_{ab}\subseteq J_{\mu(a)\mu(b)}$ for all $78$ pairs. If $E\ge B$ on every configuration of distinct points in $J$, then $E\ge B$ on every configuration of distinct points in $I$.
\end{lemma}

\begin{proof}
For $Y$ in $I$ define $X$ by $x_{\mu(a)}=y_a$. Then $t_{\mu(a)\mu(b)}(X)=t_{ab}(Y)\in J_{\mu(a)\mu(b)}$, so $X$ lies in $J$, and $E(Y)=E(X)\ge B$.
\end{proof}

The checker verifies all $78$ containments in exact rational arithmetic; no symmetry argument is needed.

\subsection{The non-candidate cells}
The $190$ non-candidate cells fall into two groups by the numerical minimum of $E$ over the cell.

\begin{certificate}[Non-candidate cells]\label{cert:cells}
\begin{enumerate}
\item \emph{Near cells.} Eight cells contain configurations within $2.3\cdot10^{-3}$ of $\Estar$ (num.). Four of them differ from the candidate cell, up to isomorphism, by moving one pair across the threshold; each is closed by a degree-$8$ singleton certificate on the corresponding single-flip cell, transported by an explicit permutation (Lemma~\ref{lem:transport}). The margins $B-\Ecap$ are $1.828\cdot10^{-4}$, $6.894\cdot10^{-4}$, $1.481\cdot10^{-3}$ and $1.927\cdot10^{-3}$. The other four differ by two pairs and are closed by degree-$8$ certificates on the cell itself, with margins $1.603\cdot10^{-3}$, $1.149\cdot10^{-3}$, $1.833\cdot10^{-3}$ and $2.119\cdot10^{-3}$.
\item \emph{Far cells.} The remaining $182$ cells are each closed by a degree-$6$ singleton certificate on the cell itself, with margins at least $1.368\cdot10^{-2}$.
\end{enumerate}
Every certificate passes the exact checker with $B>\Ecap$, and each cell is bound to its final pattern of the cover tree by an explicit isomorphism.
\end{certificate}

Hence no configuration with $E\le\Ecap$ lies in a non-candidate cell.

\subsection{The candidate cell}\label{sec:candcell}
The candidate cell $C_0$ contains the reference configuration $q$ in some labelling, and with it configurations of energy below $\Ecap$, so it cannot be excluded. Instead we split it into pieces. All pieces but one are excluded by energy; on the remaining piece, a penalty certificate bounds the Gram distance to $\tau$.

Let $\tau^0\in2^{-30}\mathbb Z^{78}$ be the stored dyadic penalty centre, transported to the labels of $C_0$. It was obtained by rounding a numerical Gram vector of a low-energy configuration in $C_0$; its distance from the reference $\tau$ is checked separately (Certified fact~\ref{cert:candidate}(3)). Let $\mathrm{Aut}(C_0)$ be the group of label permutations preserving the pattern; it has order $4$ (numerically, its elements are induced by the four symmetries of the minimizer). For a pair $p$ let $J_p(0.1)$ be the interval of $p$ in the domain of the central certificate, namely $[\tau^0_p-\frac1{10},\tau^0_p+\frac1{10}]$ intersected with the pattern interval, with endpoints rounded outward to $2^{-24}$. To construct $J_p(0.2)$, round $\tau^0_p\pm\frac15$ outward to $2^{-24}$, intersect with the pattern interval, and replace these intervals by their hull over each $\mathrm{Aut}(C_0)$-orbit of pairs. The soundness of transport rests on exact interval containments (Lemma~\ref{lem:transport}), not on any invariance of $\tau^0$.

\begin{definition}[Peel tree]\label{def:peel}
Fix an order $p_1,\dots,p_{78}$ of the pairs. For a cell $I$ and a pair $p$, a \emph{split} at $v\in\interior I_p$ replaces $I$ by the two cells with $I_p$ replaced by $I_p\cap(-\infty,v]$ and $I_p\cap[v,\infty)$. A \emph{peel tree} is a finite binary tree of such splits rooted at $C_0$; its leaves are the \emph{pieces}.
\end{definition}

Since every split is into two closed cells whose union is the parent, the pieces cover $C_0$, and a value on a split face belongs to both sides. The tree used in the proof has the following shape.
\begin{itemize}
\item \emph{Main chain.} For $m=1,\dots,78$ in turn, the current cell is split at the two faces of $J_{p_m}(0.1)$. The two outer sides are \emph{slabs}; the middle continues the chain. When an outer side is empty (because $J_{p_m}(0.1)$ extends past the end of the pattern interval), no slab is produced; $150$ slabs remain. After the last pair the middle is the \emph{central piece}, on which every pair lies in $J_p(0.1)$.
\item \emph{Slabs.} A slab of $p=p_m$ is split at the face of $J_p(0.2)$ into a \emph{far part}, where $p$ lies outside $J_p(0.2)$, and a \emph{shell}, where $p$ lies between the faces of $J_p(0.1)$ and $J_p(0.2)$. The far part is closed directly when possible, by a certificate on the cell $A(p)$: in $A(p)$, the pair $p$ is far, the pairs in strictly earlier pair orbits lie in $J(0.2)$, and the remaining pairs retain their pattern intervals. The shell is split by a sub-chain over the later pairs at the faces of $J(0.2)$: a side node in which a later pair $r$ leaves $J_r(0.2)$ lies in a cell of type $A(r)$, and the final node lies in the cell $B(p)$ in which $p$ is in the shell and every other pair lies in $J(0.2)$. Shell certificate domains use orbit-conservative shell endpoints. Where necessary, a piece is split recursively at stored certificate-domain endpoints until every resulting box is contained in a transported certificate domain.
\end{itemize}
The order lists the pair orbits of $\mathrm{Aut}(C_0)$ by decreasing numerical margin of their far parts, so that the hardest slabs are peeled last, when most other pairs are already confined to $J(0.1)$.

\begin{certificate}[Candidate cell]\label{cert:candidate}
The peel tree has $11{,}366$ pieces.
\begin{enumerate}
\item On each of $11{,}365$ pieces, a degree-$6$ or degree-$8$ singleton certificate, transported by an element of $\mathrm{Aut}(C_0)$ composed with a relabelling (Lemma~\ref{lem:transport}), gives $E\ge B>\Ecap$. Only $110$ distinct certificates are used, one per $\mathrm{Aut}(C_0)$-orbit of piece types. The smallest margin is $B-\Ecap>5.498\cdot10^{-5}$.
\item On the central piece, a degree-$8$ certificate with penalty $P(t)=\tfrac{3}{1000}(t-\tau^0_p)^2$ on every pair gives $E(X)\ge B+\tfrac{3}{1000}\|t(X)-\tau^0\|^2$, with $0<\Ecap-B\le5.253\cdot10^{-6}$.
\item $\|\tau^0\circ\sigma_0-\tau\|\le b:=49/10^9$, for the label bijection $\sigma_0$ between $C_0$ and the reference labelling.
\end{enumerate}
\end{certificate}

\begin{proof}[Proof of Proposition~\ref{prop:A}]
Let $X\in\Conf$ with $E(X)\le\Ecap$. By the cover, the exclusions and Certified fact~\ref{cert:cells}, some relabelling $Y$ of $X$ lies in $C_0$. By Certified fact~\ref{cert:candidate}(1), $Y$ lies in no piece other than the central one, so it lies in the central piece. Item~(2) and Theorem~\ref{thm:TT} give
\[
 \|t(Y)-\tau^0\|^2\le\frac{\Ecap-B}{3/1000}\le a^2,\qquad a=\frac{418425177}{10^{10}},
\]
where the second inequality is checked in exact rational arithmetic (numerically $(\Ecap-B)/(3/1000)\approx1.7508\cdot10^{-3}$). With $\sigma=\sigma_0$, item~(3) and the triangle inequality give $\Gt(Y_\sigma)\le a+b=\delta_A$. Since $Y_\sigma$ is a relabelling of $X$, the proposition follows.
\end{proof}

\begin{remark}[Why full cells]
The near cells contain configurations within $2.3\cdot10^{-3}$ of $\Estar$ (num.). A certificate on a full cell uses the intervals of all $78$ inner products, and degree $6$ or $8$ suffices for every full cell and every piece of the candidate cell. An exclusion of a partial pattern must instead hold for all placements of the free points.
\end{remark}

\section{Registration and the radial collar}\label{sec:basin}

We prove Proposition~\ref{prop:B}. A configuration whose Gram vector is within $\delta_A$ of $\tau$ is aligned with $q$ by an orthogonal transformation and written in tangent coordinates $v$ at $q$, with $|v|<41/2000$ (Lemma~\ref{lem:R1}). On this whole ball of tangent vectors, the energy is bounded below by $|v|^2/256-10^{-14}|v|$ (Theorem~\ref{thm:collar}). Together they confine every configuration of energy at most $E(q)$ to a ball of radius $3\cdot10^{-12}$.

\subsection{Alignment}
For $Y\in(\Sph)^{13}$ put
\[
 \delta_q(Y)=\Bigl(\sum_{i<j}(\ip{y_i}{y_j}-\ip{q_i}{q_j})^2\Bigr)^{1/2}.
\]
By Certified fact~\ref{cert:reference}(2) and the triangle inequality in $\R^{78}$, $\delta_q(Y)\le\Gt(Y)+\eta_\tau$. The \emph{gauge-tangent space} at $q$ is
\[
 \Tq=\Bigl\{x\in(\R^3)^{13}:\ \ip{q_i}{x_i}=0\ (0\le i\le12),\ \sum_iq_i\times x_i=0\Bigr\}=\{x:\pi_q(x)=0\},
\]
the orthogonal complement, inside the tangent space at $q$, of the infinitesimal rotations; $\dim\Tq=23$. For $v\in\Tq$ with $|v_i|\le1$ the \emph{chart} is $X(v)=(X_0(v),\dots,X_{12}(v))$, $X_i(v)=\sqrt{1-|v_i|^2}\,q_i+v_i\in\Sph$.

\begin{lemma}[Procrustes bounds]\label{lem:procrustes}
Let $Y\in(\Sph)^{13}$ be aligned with $q$, and put $d_i=y_i-q_i$ and $D^2=\sum_i|d_i|^2$. Then
\begin{enumerate}
\item $S=\sum_iy_iq_i^{\mathsf T}$ is symmetric positive semidefinite; equivalently $\sum_iq_i\times y_i=0$ and $S\succeq0$;
\item $D^2\le\frac34\delta_q(Y)^2$;
\item $\pi_q(d)\le\frac14D^4$, and $\sum_{i<j}\ip{d_i}{d_j}^2\le\frac12D^4$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $U=I$ maximizes $U\mapsto\operatorname{tr}(US)$ over $\OO$. The first-order condition for rotations says that $S$ is symmetric, which is $\sum_iq_i\times y_i=0$. Comparing with $U$ a reflection or a rotation by $\pi$ shows that $S$ has no negative eigenvalue: otherwise $\operatorname{tr}(US)>\operatorname{tr}S$ for a suitable such $U$.

(2) Put $N=\sum_id_id_i^{\mathsf T}$, $T=\sum_id_iq_i^{\mathsf T}$ and $R=\sum_iq_iq_i^{\mathsf T}$. By (1), $T=S-R$ is symmetric. The full $13\times13$ Gram difference $G(Y)-G(q)$ has zero diagonal, so its squared Frobenius norm is $2\delta_q^2$. Expanding $y_i=q_i+d_i$ gives the identity
\[
 \|G(Y)-G(q)\|_F^2=\operatorname{tr}(N^2+4NT+2T^2+2NR)
 =\operatorname{tr}\bigl(N+\tfrac43T\bigr)^2+\tfrac29\operatorname{tr}T^2+\tfrac43\operatorname{tr}(NS)+\tfrac23\operatorname{tr}(NR).
\]
All four terms are non-negative ($N,S,R\succeq0$). By Certified fact~\ref{cert:reference}(3), $R\succeq4I$, so $\frac23\operatorname{tr}(NR)\ge\frac83\operatorname{tr}N=\frac83D^2$. Hence $2\delta_q^2\ge\frac83D^2$.

(3) Since $|y_i|=|q_i|=1$, $\ip{q_i}{d_i}=-\frac12|d_i|^2$, and $\sum_iq_i\times d_i=\sum_iq_i\times y_i=0$ by (1). Hence $\pi_q(d)=\frac14\sum_i|d_i|^4\le\frac14D^4$. Finally $\sum_{i<j}\ip{d_i}{d_j}^2\le\sum_{i<j}|d_i|^2|d_j|^2\le\frac12D^4$.
\end{proof}

\begin{lemma}[Registration]\label{lem:R1}
Let $Y\in(\Sph)^{13}$ with $\Gt(Y)\le\delta_A$. Then there are $U\in\OO$ and $v\in\Tq$ such that $UY$ is aligned with $q$, $UY=X(v)$, and
\[
 \|UY-q\|<r_R:=\frac{41}{2000},\qquad |v|<r_R .
\]
\end{lemma}

\begin{proof}
Choose $U$ with $UY$ aligned with $q$ (it exists by compactness), and write $Y$ for $UY$; $\Gt$ and $\delta_q$ are invariant under $\OO$. Then $\delta_q(Y)\le\delta:=\delta_A+10^{-16}\le0.041843$. Let $d$, $D$ be as in Lemma~\ref{lem:procrustes} and $X=D^2$. Since $\ip{y_i}{y_j}-\ip{q_i}{q_j}=L_{ij}(d)+\ip{d_i}{d_j}$, Lemma~\ref{lem:procrustes}(3) and the triangle inequality in $\R^{78}$ give $\bigl(\sum_{i<j}L_{ij}(d)^2\bigr)^{1/2}\le\delta+cX$ with $c=71/100\ge1/\sqrt2$, and $64\pi_q(d)\le16X^2$. By Certified fact~\ref{cert:reference}(4) with $s_0=17/4$,
\[
 s_0X\le(\delta+cX)^2+16X^2,\qquad\text{that is,}\qquad \varphi(X):=s_0X-\delta^2-2c\delta X-(c^2+16)X^2\le0 .
\]
The quadratic $\varphi$ is concave, and with $\delta=0.041843$ exact arithmetic gives $\varphi(r_R^2)>7.3\cdot10^{-6}>0$ and $\varphi(\frac34\delta^2)>3.7\cdot10^{-3}>0$; since $\varphi$ is concave, it is positive on the whole interval $[r_R^2,\frac34\delta^2]$. (The value $\delta$ enters $\varphi$ with negative coefficients, so the bound $\delta_q\le\delta$ suffices.) By Lemma~\ref{lem:procrustes}(2), $X\le\frac34\delta^2$. Hence $X<r_R^2$, that is, $D<r_R$.

Put $v_i=y_i-\ip{q_i}{y_i}q_i$. Then $\ip{q_i}{v_i}=0$, $q_i\times v_i=q_i\times y_i$, so $v\in\Tq$ by Lemma~\ref{lem:procrustes}(1), and $|v_i|\le|d_i|$, so $|v|\le D<r_R$. Finally $\ip{q_i}{y_i}=1-\frac12|d_i|^2>0$, so $y_i$ is the point of the sphere with tangential part $v_i$ and positive normal part, that is, $y_i=X_i(v)$.
\end{proof}

\subsection{The radial collar}\label{sec:collar}
\begin{theorem}[Radial collar]\label{thm:collar}
For every $v\in\Tq$ with $|v|\le r_R=41/2000$,
\[
 E(X(v))-E(q)\ \ge\ m|v|^2-g|v|,\qquad m=\frac1{256},\quad g=10^{-14}.
\]
\end{theorem}

The proof has four steps: an exact expansion of each pair term with a remainder of order five; explicit coordinates on $\Tq$; a rigorous replacement of the irrational coefficients by dyadic ones; and a sum-of-squares certificate for the resulting polynomial of degree four in $26$ variables. Throughout, $v\in\Tq$, $V=|v|\le R:=r_R$, $x_i=|v_i|^2$, and for a pair $i<j$ we write $t_0=\ip{q_i}{q_j}$, $w=f(t_0)$, $d^2=x_i+x_j\le V^2$,
\[
 a=\ip{q_i}{v_j},\quad b=\ip{v_i}{q_j},\quad c=\ip{v_i}{v_j},\quad \tau=\ip{X_i(v)}{X_j(v)}-t_0 .
\]
Since $|X_i(v)-q_i|^2=2-2\sqrt{1-x_i}\le2x_i$, the points of $X(v)$ are within $2R$ of those of $q$, and as $\ip{q_i}{q_j}\le5/8$ (Certified fact~\ref{cert:reference}(1)) and $16R^2<2-2\cdot\frac58$, they are pairwise distinct. So $E(X(v))-E(q)=\sum_{i<j}\bigl(f(t_0+\tau)-f(t_0)\bigr)$.

\emph{Step 1: the pair polynomial.} Put
\[
 L=a+b,\qquad Q=c-\tfrac12t_0d^2,\qquad C=-\tfrac12(x_ia+x_jb),\qquad U=-\tfrac18t_0(x_i-x_j)^2 .
\]
\begin{lemma}[Pair expansion]\label{lem:pairB}
If $d\le1/16$, then $|\tau-L-Q-C|\le\frac14d^4$ and $|\tau-L-Q-C-U|\le\frac14d^5$.
\end{lemma}

\begin{proof}
With $g_k=1-\sqrt{1-x_k}$, so that $x_k=2g_k-g_k^2$ and $0\le g_k\le\frac{33}{64}x_k$ for $x_k\le1/256$, expanding $X_i(v)=(1-g_i)q_i+v_i$ gives the exact identity
\[
 \tau-L-Q-C=t_0\bigl(g_ig_j-\tfrac12g_i^2-\tfrac12g_j^2\bigr)-\tfrac12g_i^2a-\tfrac12g_j^2b,
\]
where $\ip{q_i}{v_i}=0$ is not needed. Call the right side $r$ and put $G=g_i^2+g_j^2$; since $x_i^2+x_j^2\le d^4$, we have $G\le(\frac{33}{64})^2d^4$. The first term of $r$ equals $-\frac12t_0(g_i-g_j)^2$, which is at most $\frac12G$ in absolute value, and the last two are at most $\frac12Gd$ since $|a|,|b|\le d$ and $|t_0|\le1$. Hence $|r|\le\frac12G(1+d)\le(\frac{33}{64})^2\cdot\frac{17}{32}d^4<\frac14d^4$. For the second estimate, $x_k=2g_k-g_k^2$ gives $|g_i-g_j-\frac12(x_i-x_j)|=\frac12|g_i^2-g_j^2|\le\frac12G$, the bounds on $g_k$ give $|g_i-g_j+\frac12(x_i-x_j)|\le\frac{97}{64}d^2$, and therefore $|\frac12(g_i-g_j)^2-\frac18(x_i-x_j)^2|\le\frac12\cdot\frac G2\cdot\frac{97}{64}d^2$; together with the last two terms of $r$ this gives $|r-U|\le G\bigl(\frac d2+\frac{97}{256}d^2\bigr)<\frac14d^5$.
\end{proof}

Let $A=w^3$, $F=\frac32w^5$ and $H=\frac52w^7$ be the Taylor coefficients of $f$ at $t_0$ (Lemma~\ref{lem:cubic}), and define the \emph{pair polynomial}
\[
 P_{ij}=A(L+Q+C+U)+F(L^2+2LQ+Q^2+2LC)+H(L^3+3L^2Q).
\]
By Lemma~\ref{lem:cubic}, $f(t_0+\tau)-f(t_0)\ge A\tau+F\tau^2+H\tau^3=P_{ij}+e_{ij}$ with
\begin{multline*}
 e_{ij}=A(\tau-L-Q-C-U)+F\bigl(2L(Z-Q-C)+(Z-Q)(Z+Q)\bigr)\\
 +H\bigl(3L^2(Z-Q)+3LZ^2+Z^3\bigr),\qquad Z=\tau-L,
\end{multline*}
where the two brackets are the identities $\tau^2-(L^2+2LQ+Q^2+2LC)$ and $\tau^3-(L^3+3L^2Q)$.

\begin{lemma}[Tail]\label{lem:tail}
Let $t_0\in[l,h]$ with rationals $l,h$, let $T\ge\max(|l|,|h|)$, $0\le T_*\le|t_0|$ and $w^+\ge w$, and let
\[
 s\ge\tfrac{23}{16}\bigl(1-\tfrac12T_*^2\bigr),\quad p\ge\tfrac12(1+T),\quad h_3=\tfrac38,\quad j=p+\tfrac1{128} .
\]
If $d\le R$, then $|L|\le sd$, $|Q|\le pd^2$, $|\tau-L-Q|\le h_3d^3$, $|\tau-L|\le jd^2$, and $|e_{ij}|\le K_{ij}d^5$ with
\[
 K_{ij}=\tfrac14(w^+)^3+\tfrac32(w^+)^5\bigl(\tfrac s2+h_3(j+p)\bigr)+\tfrac52(w^+)^7\bigl(3s^2h_3+3sj^2+Rj^3\bigr).
\]
\end{lemma}

\begin{proof}
Since $v_j\perp q_j$, $|a|\le\sqrt{1-t_0^2}\,|v_j|$, and similarly for $b$; hence $|L|\le\sqrt2\sqrt{1-t_0^2}\,d\le sd$. The bound on $Q$ is immediate, and $|C|\le\frac{23}{64}d^3$. With Lemma~\ref{lem:pairB} and $d\le R$, $|\tau-L-Q|\le|C|+\frac14d^4\le(\frac{23}{64}+\frac R4)d^3\le h_3d^3$, and $|\tau-L|\le|Q|+h_3d^3\le(p+h_3R)d^2\le jd^2$, since $\frac{23}{64}+\frac R4\le\frac38$ and $\frac38R\le\frac1{128}$. Inserting them into the three terms of $e_{ij}$ gives the three terms of $K_{ij}$; the last uses $d^6\le Rd^5$.
\end{proof}

Since $d^5\le R^3d^2=R^3(x_i+x_j)$, the row-sum inequality $\sum_{i<j}K_{ij}(x_i+x_j)\le(\max_i\sum_{j\ne i}K_{ij})\sum_ix_i$ gives
\begin{equation}\label{eq:Psum}
 E(X(v))-E(q)\ \ge\ \sum_{i<j}P_{ij}-83R^3V^2 ,
\end{equation}
once the $78$ brackets $[l,h]\ni t_0$ and the constants of Lemma~\ref{lem:tail} are fixed so that every row sum is below $83$. The checker verifies the row sums of rational upper bounds for the $K_{ij}$; the largest of these rounded-up row sums is $677135/8192\approx82.65808$ (the unrounded value is $\approx82.6580088$).

\emph{Step 2: coordinates.} For each $i$, two vectors $a_{2i},a_{2i+1}$ on the grid $2^{-80}\mathbb Z^3$ are stored, and $B_{ic}=p_i\times a_{2i+c}$ ($c=0,1$). Then $\ip{p_i}{B_{ic}}=0$, and the checker verifies $\det(B_{i0},B_{i1},p_i)\ne0$, so $B_{i0},B_{i1}$ span the tangent plane at $q_i$. Every $v\in\Tq$ has unique coordinates $y\in\R^{26}$ with
\[
 v_i=|p_i|\,(y_{i0}B_{i0}+y_{i1}B_{i1}),\qquad |v_i|^2=y_i^{\mathsf T}G_iy_i,\quad G_i=|p_i|^2\,[B_{i0}\,B_{i1}]^{\mathsf T}[B_{i0}\,B_{i1}],
\]
and the checker verifies $(1-\theta_G)I\prec G_i\prec(1+\theta_G)I$ with $\theta_G=2^{-40}$, using the rational entries $|p_i|^2$. Hence $(1-\theta_G)|y|^2\le V^2\le(1+\theta_G)|y|^2$. The rotation constraint becomes linear in $y$ with rational coefficients: $\sum_iq_i\times v_i=\sum_ip_i\times(y_{i0}B_{i0}+y_{i1}B_{i1})=0$, which we write as $\ell_k(y)=0$ ($k=0,1,2$) with integer coefficients after scaling by $2^{177}$. Finally put $\hat y=y/\rho$ with $\rho=21/1024$; since $R^2\le(1-\theta_G)\rho^2$, every $v\in\Tq$ with $V\le R$ has $|\hat y|\le1$ and $\ell_k(\hat y)=0$.

\emph{Step 3: dyadic coefficients.} With $B_iy_i=y_{i0}B_{i0}+y_{i1}B_{i1}$, we use the five \emph{atoms}
\[
 \ip{p_i}{B_jy_j},\quad \ip{p_j}{B_iy_i},\quad \ip{B_iy_i}{B_jy_j},\quad x_i=y_i^{\mathsf T}G_iy_i,\quad x_j=y_j^{\mathsf T}G_jy_j,
\]
which are polynomials in $y$ with dyadic coefficients (the entries of $G_i$ involve $|p_i|^2$, which is dyadic). In terms of them, $a=\frac{|p_j|}{|p_i|}\ip{p_i}{B_jy_j}$, $b=\frac{|p_i|}{|p_j|}\ip{p_j}{B_iy_i}$ and $c=|p_i||p_j|\ip{B_iy_i}{B_jy_j}$. Substituting into $P_{ij}$ and absorbing the norm ratios and products into the coefficients gives $P_{ij}=\sum_\mu\kappa_\mu\,\mathrm{atom}^{e_\mu}$, a sum of $33$ products of atoms whose coefficients $\kappa_\mu$ are polynomials in the irrational numbers $w$, $t_0$, $|p_j|/|p_i|$, $|p_i|/|p_j|$ and $|p_i||p_j|$. The certificate stores dyadic values $\hat\kappa_\mu$, and the checker proves $|\kappa_\mu-\hat\kappa_\mu|\le2^{-120}$: it evaluates $\kappa_\mu$ exactly at a dyadic point $\hat x$ that lies within $2^{-190}$ of the irrational arguments (verified by comparing squares), and adds an explicit Lipschitz bound. Since every atom is at most $2V\le1$ in absolute value, replacing $\kappa$ by $\hat\kappa$ changes $\sum_{i<j}P_{ij}$ by at most $78\cdot66\cdot2^{-120}V$. The result is a polynomial $\hat P(y)=\sum_{i<j}\hat P_{ij}(y)$ of degree four with dyadic coefficients and $2{,}923$ terms ($16$, $302$, $848$ and $1{,}757$ in degrees $1$ to $4$); we split it as $\hat P=\hat P_1+\hat P_{\ge2}$ into its linear part and the rest.

Before the coefficients are replaced, the linear part $\sum_{i<j}AL$ is the derivative of the energy at $q$ in the direction $v$, and it is tiny because $q$ is nearly critical. Its dyadic approximation $\hat P_1$ satisfies $|\hat P_1(y)|\le6\cdot2^{-57}V$: the checker bounds the sum of the absolute values of its coefficients.

\emph{Step 4: the certified polynomial.} Let $\mu'=2714755865876689\cdot2^{-59}\approx0.0047093507$ and $\hat d=179\cdot2^{-62}$. The certificate contains a polynomial $p_c(\hat y)$ in $26$ variables with integer coefficients and homogeneous parts of degrees $2$, $3$ and $4$. The checker verifies, coefficient by coefficient over all $27{,}378$ monomials of degree $2$ to $4$ in $26$ variables, that
\[
 \hat P_{\ge2}(\rho\hat y)=\rho^2\Bigl(2^{-64}p_c(\hat y)+(\mu'+\hat d)|\hat y|^2+\Delta(\hat y)\Bigr)
\]
for a polynomial $\Delta$ whose coefficients are at most $2^{-65}$ in absolute value. Since every such monomial is bounded by $|\hat y|^2$ when $|\hat y|\le1$, we get $|\Delta(\hat y)|\le27378\cdot2^{-65}|\hat y|^2$. The term $\hat d|\hat y|^2$ is non-negative and is dropped in the lower bound below.

\begin{certificate}[Collar sum of squares]\label{cert:collar}
There are symmetric integer matrices $Q_0$ of order $377$ and $Q_1$ of order $26$, both positive definite, and polynomials $h_0,h_1,h_2$ of degree at most $3$, such that
\[
 2^{178}\,p_c(\hat y)=z(\hat y)^{\mathsf T}Q_0\,z(\hat y)+2^{178}\bigl(1-|\hat y|^2\bigr)\,\hat y^{\mathsf T}Q_1\hat y+2\sum_{k=0}^2\ell_k(\hat y)h_k(\hat y)
\]
identically, where $z(\hat y)$ is the vector of the $377$ monomials of degree $1$ and $2$ in $\hat y$.
\end{certificate}

The identity is checked coefficientwise in exact integer arithmetic, and positive definiteness by integer Cholesky witnesses (Section~\ref{sec:lean}); numerically the smallest eigenvalues of the normalized Gram matrices are about $7.3\cdot10^{-3}$. Consequently $p_c(\hat y)\ge0$ whenever $|\hat y|\le1$ and $\ell(\hat y)=0$.

\begin{proof}[Proof of Theorem~\ref{thm:collar}]
Let $v\in\Tq$ with $V\le R$, and let $\hat y$ be its scaled coordinates, so $|\hat y|\le1$, $\ell(\hat y)=0$ and $p_c(\hat y)\ge0$. We have $\rho^2|\hat y|^2=|y|^2$ and $V^2/(1+\theta_G)\le|y|^2\le V^2/(1-\theta_G)\le2V^2$. Collecting \eqref{eq:Psum} and Steps~3 and~4,
\[
 E(X(v))-E(q)\ \ge\ \mu'|y|^2-DV^2-G_1V,
\]
with $D=83R^3+27378\cdot2^{-64}$ and $G_1=6\cdot2^{-57}+78\cdot66\cdot2^{-120}$.
Here $D\approx7.15055\cdot10^{-4}$, and exact arithmetic gives $\mu'-(m+D)(1+\theta_G)>8.8\cdot10^{-5}$ and $G_1<4.2\cdot10^{-17}<g$. Since $\mu'|y|^2\ge\mu'V^2/(1+\theta_G)\ge(m+D)V^2$, we get $E(X(v))-E(q)\ge mV^2-gV$.
\end{proof}

\begin{remark}
The constant $m=1/256$ is about a fifth of the smallest stiffness of the energy at $q$ in the gauge-tangent directions (Table~\ref{tab:compare}). The loss comes from the tail term $83R^3$ and from the shape of the ball; the sum-of-squares certificate itself retains the cubic and quartic terms of the pair polynomials built from the cubic minorant (the quartic Taylor term $\frac{35}8w^9L^4$ of the energy is not among them), so no comparison of the cubic term with the quadratic term is needed on the ball. The linear term $g|v|$ is needed because $q$ is a rounded configuration and not an exact critical point.
\end{remark}

\subsection{Proof of Proposition~\ref{prop:B}}
Let $X$, $\sigma$ be as in Proposition~\ref{prop:B}. Lemma~\ref{lem:R1}, applied to $Y=X_\sigma$, gives $U\in\OO$ and $v\in\Tq$ with $UX_\sigma$ aligned with $q$, $UX_\sigma=X(v)$ and $V=|v|<r_R$. Since $E(X(v))=E(X)\le E(q)$, Theorem~\ref{thm:collar} gives $mV^2-gV\le0$, hence $V\le g/m=2.56\cdot10^{-12}$. Moreover $|X_i(v)-q_i|^2=(1-\sqrt{1-|v_i|^2})^2+|v_i|^2\le|v_i|^4+|v_i|^2$, so
\[
 \|UX_\sigma-q\|^2\le V^2+V^4\le(g/m)^2+(g/m)^4<(3\cdot10^{-12})^2 .
\]
Finally $mV^2-gV\ge-g^2/(4m)=-6.4\cdot10^{-27}$, so $E(X)\ge E(q)-6.4\cdot10^{-27}$.\qed

\section{Uniqueness near a critical point}\label{sec:local}

We prove Proposition~\ref{prop:C}. The argument compares the energies of two nearby configurations through the exact cubic Taylor identity, using criticality to cancel the first-order term and a positive-definiteness certificate for the second-order term.

\subsection{Forms}
For $Y\in\Conf$ let $t^Y_{ij}=\ip{y_i}{y_j}$ (so $t^Y_{ij}<1$ for $i\ne j$) and let $\alpha^Y_{ij}=f'(t^Y_{ij})$, $\beta^Y_{ij}=f''(t^Y_{ij})/2$ and $\chi^Y_{ij}=f'''(t^Y_{ij})/6$ be the Taylor coefficients of Lemma~\ref{lem:cubic}; all are positive. For $x\in(\R^3)^{13}$ define
\[
 L^Y_{ij}(x)=\ip{y_i}{x_j}+\ip{x_i}{y_j},\qquad
 \psi^Y_{ij}(x)=\ip{x_i}{x_j}-\tfrac12t^Y_{ij}(|x_i|^2+|x_j|^2),
\]
and the quadratic form
\[
 Q_Y(x)=\sum_{i<j}\alpha^Y_{ij}\psi^Y_{ij}(x)+\beta^Y_{ij}L^Y_{ij}(x)^2 .
\]
For $v$ tangent at $Y$, $Q_Y(v)$ is the second-order part of $E$ at $Y$ along the chart $\sqrt{1-|v_i|^2}\,y_i+v_i$. We write $Q_q$, $L_{ij}=L^q_{ij}$ and so on at the reference configuration.

\begin{lemma}[Coercivity]\label{lem:coercive}
For every $q'\in(\Sph)^{13}$ with $|q'_{ik}-p_{ik}|\le2^{-40}$ for all $i,k$, and every $x\in(\R^3)^{13}$,
\[
 Q_{q'}(x)+2^{14}\,\pi_{q'}(x)\ \ge\ \tfrac1{64}|x|^2 .
\]
In particular this holds for $q'=q$.
\end{lemma}

\begin{proof}
The form $Q_{q'}+2^{14}\pi_{q'}$ has a symmetric $39\times39$ matrix whose entries are polynomials in the coordinates of $q'$ and in the coefficients $\alpha^{q'}_{ij}$, $\beta^{q'}_{ij}$. The coordinates lie in the boxes $[p_{ik}-2^{-40},p_{ik}+2^{-40}]$, so the inner products lie in explicit rational intervals and, by the monotonicity of $f'$ and $f''$, so do the coefficients (their endpoints are checked by comparing squares). Interval arithmetic gives a rational matrix $C$ and a radius matrix $r$ with every entry of the form in $[C_{ab}-r_{ab},C_{ab}+r_{ab}]$. Put $A=C-\operatorname{diag}(\rho_a+\frac1{64})$ with $\rho_a=\sum_br_{ab}$. The checker proves $A\succeq0$ by an integer Cholesky witness. For any matrix $M$ in the interval family, $M-\frac1{64}I=A+(M-C)+\operatorname{diag}(\rho)$, and $(M-C)+\operatorname{diag}(\rho)\succeq0$ by diagonal dominance.
\end{proof}

Numerically the best constant at $q$ is about $0.0192$; the certificate uses $1/64\approx0.0156$, which leaves room for the interval widths. The penalty $2^{14}\pi_{q'}$ makes the form positive definite on all of $\R^{39}$: on the gauge-tangent space $T_{q'}$ at $q'$, where $\pi_{q'}$ vanishes, it plays no role, and on the $16$ directions normal to $T_{q'}$ (the $13$ radial directions and the $3$ rotations), where $Q$ is degenerate or not controlled, it dominates.

\subsection{Proof of Proposition~\ref{prop:C}}
We prove a quantitative version. Let $Z$, $Z'$ be as in Proposition~\ref{prop:C}, put $e=Z'-Z$, $a=10^{-6}$ and $u=\|e\|\le2\cdot10^{-6}$. Then
\begin{equation}\label{eq:propU}
 E(Z')-E(Z)\ \ge\ \Bigl[\tfrac1{64}-C_1a-\bigl(s_2B+(s_2+\tfrac u2)^3C\bigr)u-2^{14}\bigl(a+\tfrac u2\bigr)^2\Bigr]u^2,
\end{equation}
with $s_2=1415/1000$, $C_1=220$, $B=10$ and $C=18$. For $u\le2\cdot10^{-6}$ the bracket exceeds $0.0152$, so $E(Z')\le E(Z)$ forces $u=0$, that is, $Z'=Z$.

\begin{proof}[Proof of \eqref{eq:propU}]
Write $t_{ij}=t^Z_{ij}$, $\Delta_{ij}=\ip{z'_i}{z'_j}-t_{ij}$, and $\alpha,\beta,\chi,L,\psi$ for the quantities at $Z$. Then $\Delta_{ij}=L_{ij}(e)+\ip{e_i}{e_j}$.

\emph{Criticality.} The ambient gradient $F_i=F_i(Z)=\sum_{j\ne i}\alpha_{ij}z_j$ of Section~\ref{sec:reduction} is the gradient in $z_i$ of the extension $\sum_{i<j}f(\ip{z_i}{z_j})$. Since $Z$ is critical, $F_i=\lambda_iz_i$ with $\lambda_i=\sum_{j\ne i}\alpha_{ij}t_{ij}$. Since $|z'_i|=|z_i|=1$, $\ip{z_i}{e_i}=-\frac12|e_i|^2$. Hence
\[
 \sum_{i<j}\alpha_{ij}L_{ij}(e)=\sum_i\ip{F_i}{e_i}=-\tfrac12\sum_{i<j}\alpha_{ij}t_{ij}(|e_i|^2+|e_j|^2),
\]
and therefore $\sum_{i<j}\alpha_{ij}\Delta_{ij}=\sum_{i<j}\alpha_{ij}\psi_{ij}(e)$ exactly.

\emph{Expansion.} Lemma~\ref{lem:cubic} at each $t_{ij}$ gives $f(t_{ij}+\Delta_{ij})-f(t_{ij})\ge\alpha\Delta+\beta\Delta^2+\chi\Delta^3$. Expand $\beta\Delta^2=\beta L^2+2\beta L\ip{e_i}{e_j}+\beta\ip{e_i}{e_j}^2$ and drop the last term. With $\sigma_{ij}^2=|e_i|^2+|e_j|^2$ we have $|L_{ij}(e)|\le\sqrt2\sigma_{ij}\le s_2\sigma_{ij}$, $|\ip{e_i}{e_j}|\le\frac12\sigma_{ij}^2$ and $|\Delta_{ij}|\le(s_2+\frac u2)\sigma_{ij}$. Since $\sigma_{ij}^3\le u\,\sigma_{ij}^2$, the row-sum inequality gives
\[
 E(Z')-E(Z)\ \ge\ Q_Z(e)-\bigl(s_2B+(s_2+\tfrac u2)^3C\bigr)u^3,
\]
where $B$ and $C$ bound the row sums $\sum_{j\ne i}\beta_{ij}$ and $\sum_{j\ne i}\chi_{ij}$.

\emph{From $Z$ to $q$.} Since $\|Z-q\|\le a$ and $t_{ij}-t^q_{ij}=\ip{z_i-q_i}{z_j}+\ip{q_i}{z_j-q_j}$, every $|t_{ij}-t^q_{ij}|$ is at most $\sqrt2a\le2a$. The coefficients are therefore bounded through explicit rationals $m_{ij}>0$ with $m_{ij}^2\le2-2T_{ij}$, where $T_{ij}$ bounds $\ip{q_i}{q_j}$ from above plus $2a$: $\alpha^q_{ij}\le m_{ij}^{-3}$, $\beta_{ij}\le\frac32m_{ij}^{-5}$, $\chi_{ij}\le\frac52m_{ij}^{-7}$, and the Lipschitz bounds $|\alpha_{ij}-\alpha^q_{ij}|\le3m_{ij}^{-5}|t_{ij}-t^q_{ij}|$, $|\beta_{ij}-\beta^q_{ij}|\le\frac{15}2m_{ij}^{-7}|t_{ij}-t^q_{ij}|$. Comparing $Q_Z(e)$ with $Q_q(e)$ term by term, with $\lambda=1416/1000\ge s_2+a/2$, gives $|Q_Z(e)-Q_q(e)|\le C_1au^2$, where $C_1$ bounds the row sums of
\[
 K_{ij}=\lambda\bigl(3m_{ij}^{-5}+\tfrac12m_{ij}^{-3}+15m_{ij}^{-7}\bigr)+3s_2m_{ij}^{-5}.
\]
The checker verifies, in exact rational arithmetic, all these row sums: $\max_i\sum_jK_{ij}\le220$, $\max_i\sum_j\frac32m_{ij}^{-5}\le10$ and $\max_i\sum_j\frac52m_{ij}^{-7}\le18$.

\emph{Gauge.} Both $Z$ and $Z'$ are aligned with $q$, so $\sum_iq_i\times z_i=\sum_iq_i\times z'_i=0$ by Lemma~\ref{lem:procrustes}(1), and $\sum_iq_i\times e_i=0$. Moreover $\ip{q_i}{e_i}=\ip{q_i-z_i}{e_i}-\frac12|e_i|^2$, so $|\ip{q_i}{e_i}|\le(a+\frac u2)|e_i|$ and $\pi_q(e)\le(a+\frac u2)^2u^2$. By Lemma~\ref{lem:coercive}, $Q_q(e)\ge\frac1{64}u^2-2^{14}(a+\frac u2)^2u^2$.

Combining the three estimates proves \eqref{eq:propU}. At $a=10^{-6}$ and $u=2\cdot10^{-6}$ the subtracted terms are $2.2\cdot10^{-4}$, about $1.3\cdot10^{-4}$ and $6.6\cdot10^{-8}$, so the bracket exceeds $0.0152$; it is larger for smaller $u$.
\end{proof}

\begin{remark}[Why two local radii]
The estimate \eqref{eq:propU} compares the cubic remainder with the smallest stiffness $\frac1{64}$, which works only for displacements below about $10^{-4}$, and it needs criticality of one of the two configurations. The radial collar of Section~\ref{sec:basin} needs neither: it holds on the whole registered ball, but it only confines registered configurations with $E\le E(q)$ to a ball of radius $3\cdot10^{-12}$ and does not by itself exclude two distinct minimizers in that ball. The two results together give existence, location and uniqueness.
\end{remark}

\section{The minimizer as a symmetric stationary point}\label{sec:identification}

The Main Theorem determines the minimizer $\Pstar$ up to $\OO\times\Sym_{13}$ and locates it within $4\cdot10^{-12}$ of the table $p$. This section identifies it with an explicit stationary point of a six-parameter family with $C_{2v}$ symmetry, which gives its symmetry group, its coordinates to $2^{-60}$ and its energy to $60$ decimal places. These results rest on the Main Theorem, on Proposition~\ref{prop:C}, and on interval computations in Arb ball arithmetic~\cite{Johansson2017} that are checked by external programs and are not part of the formal proof. The Main Theorem does not depend on them.

\subsection{The symmetric family}
For $\vartheta=(a,b,c,d,e,f)\in\R^6$ let $P(\vartheta)=(p_0,\dots,p_{12})$ be
\begin{align*}
 p_0&=(0,0,1),\\
 p_1,p_2&=(0,\pm\sin a,\cos a), \qquad p_3,p_4=(0,\pm\sin b,\cos b),\\
 p_5,p_6&=(\pm\sin c,0,\cos c), \qquad p_7,p_8=(\pm\sin d,0,\cos d),\\
 p_9,\dots,p_{12}&=(s_1\sin e\cos f,\ s_2\sin e\sin f,\ \cos e),\quad (s_1,s_2)=(+,+),(+,-),(-,+),(-,-).
\end{align*}
The group $C_{2v}$ generated by the reflections in the planes $x=0$ and $y=0$ maps $P(\vartheta)$ to itself up to relabelling. The point orbits are $\{0\}$, $\{1,2\}$, $\{3,4\}$, $\{5,6\}$, $\{7,8\}$ and $\{9,10,11,12\}$. Write $E_{\mathrm{red}}(\vartheta)=E(P(\vartheta))$.

\begin{lemma}[Certified stationary configuration]\label{lem:pstar}
\begin{enumerate}
\item $\nabla E_{\mathrm{red}}$ has a unique zero $\vartheta^*$ in a Krawczyk box $\mathbf X_0$ of half-width approximately $10^{-6}$ per coordinate (an Arb ball of radius $10^{-6}$ around a floating-point centre), and $\vartheta^*$ lies in a rational sub-box $\Theta^*$ of width about $1.2\cdot10^{-178}$. The leading principal minors of the Hessian of $E_{\mathrm{red}}$ are positive on $\Theta^*$.
\item $P(\vartheta^*)$ is a critical point of $E$ on $(\Sph)^{13}$.
\item Every coordinate of $p$ is the correct rounding of the corresponding coordinate of $P(\Theta^*)$ to the grid $2^{-60}\mathbb Z$; in particular $|P(\vartheta^*)_{ik}-p_{ik}|\le2^{-60}$.
\item $E_{\mathrm{red}}(\vartheta^*)$ lies in a stored rational interval of width about $1.76\cdot10^{-177}$; in decimal,
\begin{gather*}
 E_{\mathrm{red}}(\vartheta^*)=58.853230611702448163663915896951968972\,903040254808665960700744+\varepsilon,\\
 0\le\varepsilon<10^{-60}.
\end{gather*}
\item The group of orthogonal maps $Q$ with $QP(\vartheta^*)=P(\vartheta^*)_\sigma$ for some $\sigma\in\Sym_{13}$ is exactly $C_{2v}$.
\end{enumerate}
\end{lemma}

To $30$ digits,
\begin{gather*}
 a^*\approx0.913102589156766369944125863280,\quad b^*\approx2.61192862948635162098832359298,\\
 c^*\approx1.04649861581198380333108676657,\quad d^*\approx2.14674543667319069673155602190,\\
 e^*\approx1.67533701472724121133378630579,\quad f^*\approx0.947977214862185459844326269854 .
\end{gather*}
In degrees, the polar angles are about $52.32^\circ$, $149.65^\circ$, $59.96^\circ$, $123.00^\circ$ and $95.99^\circ$.

\begin{proof}
(1) \emph{Krawczyk.} The gradient and Hessian of $E_{\mathrm{red}}$ are evaluated in Arb ball arithmetic at $600$ bits by forward-mode automatic differentiation. With $F=\nabla E_{\mathrm{red}}$, midpoint $\hat\vartheta$ and an approximate inverse $Y$ of $F'(\hat\vartheta)$, the Krawczyk operator~\cite{Krawczyk1969,Moore2009}
\[
 K(\mathbf X)=\hat\vartheta-Y F(\hat\vartheta)+(I-YF'(\mathbf X))(\mathbf X-\hat\vartheta)
\]
satisfies $K(\mathbf X)\subset\interior\mathbf X$ for $\mathbf X=\mathbf X_0$, which proves existence and uniqueness of a zero in $\mathbf X_0$; the inclusion is iterated to the final box $\Theta^*$, whose rational endpoints are stored. The Hessian minors are enclosed on $\Theta^*$ and are positive.

(2) \emph{Symmetric criticality}~\cite{Palais1979}. Each element of $C_{2v}$, combined with the permutation it induces on the labels, fixes $P(\vartheta)$ and preserves $E$, so the Riemannian gradient of $E$ at $P(\vartheta)$ lies in the subspace $V$ of invariant tangent vectors. Counting per orbit, $\dim V=0+1+1+1+1+2=6$: the axis point has no invariant tangent direction, each two-point orbit contributes one, and the generic orbit two. The derivative $dP_\vartheta$ maps $\R^6$ injectively into $V$, since the Gram matrix of the six parameter derivatives is $\operatorname{diag}(2,2,2,2,4,4\sin^2e)$ and $\sin e\neq0$ on $\Theta^*$. Hence $dP_{\vartheta}(\R^6)=V$, and $\nabla E_{\mathrm{red}}(\vartheta^*)=0$ gives that $P(\vartheta^*)$ is critical.

(3), (4) By interval evaluation on $\Theta^*$, at $800$ bits for the coordinates and at $1{,}200$ bits for the energy, with exact comparison against the grid points and the stored interval; the energy enclosure is the intersection of the direct enclosure on $\Theta^*$ with a second-order Taylor enclosure about the centre of $\Theta^*$.

(5) Interval substitution gives
\begin{gather*}
 \sum_i P(\vartheta^*)_i=(0,0,\,s^*),\\
 s^*=1+2\cos a^*+2\cos b^*+2\cos c^*+2\cos d^*+4\cos e^*\approx-0.0088204\neq0 .
\end{gather*}
An orthogonal $Q$ that permutes the points fixes this vector, hence fixes the $z$-axis pointwise and preserves heights. The six heights $1,\cos a^*,\dots,\cos e^*$ are distinct, so $Q$ maps $\{p_1,p_2\}$ to itself, and therefore preserves the $y$-axis since $\sin a^*\ne0$; likewise $\{p_5,p_6\}$ forces it to preserve the $x$-axis. Hence $Q=\operatorname{diag}(\pm1,\pm1,1)$, and all four of these maps preserve $P(\vartheta^*)$.
\end{proof}

\subsection{Identification}
\begin{theorem}[Identification]\label{thm:identification}
$P(\vartheta^*)\in\Orb(\Pstar)$. Consequently:
\begin{enumerate}
\item the minimizer has a representative, $P(\vartheta^*)$, whose coordinates agree with the table $p$ to within $2^{-60}$;
\item its symmetry group, the group of orthogonal maps that permute its points, is exactly $C_{2v}$ for the representative $P(\vartheta^*)$, and conjugate to $C_{2v}$ in $\OO$ for every other representative;
\item $\Estar=E_{\mathrm{red}}(\vartheta^*)$, whose first $60$ decimals are given in Lemma~\ref{lem:pstar}(4);
\item the reduced Hessian at $\vartheta^*$ is positive definite; the contact pattern of the minimizer at threshold $1/10$ is the triangulation of Figure~\ref{fig:contact}; its inner products avoid the interval $(-0.1043,0.3060)$; and its extreme inner products are $\approx0.611293$ and $\approx-0.998666$.
\end{enumerate}
\end{theorem}

\begin{proof}
Put $Y=P(\vartheta^*)$. By Lemma~\ref{lem:pstar}(3) and Certified fact~\ref{cert:reference}(1), every coordinate of $Y-q$ is at most $2^{-60}+2^{-40}$ in absolute value, so $\|Y-q\|<10^{-6}$. Let $U\in\OO$ align $Y$ with $q$. Since $U=I$ is a competitor in the alignment, $\|UY-q\|\le\|Y-q\|<10^{-6}$. By Lemma~\ref{lem:pstar}(2), $UY$ is a critical point of $E$, and its points are distinct. In the proof of the Main Theorem, $\Pstar$ was chosen aligned with $q$ and with $\|\Pstar-q\|\le3\cdot10^{-12}$, and $E(\Pstar)\le E(UY)$ because $\Pstar$ is a global minimizer. Proposition~\ref{prop:C} with $Z=UY$ and $Z'=\Pstar$ gives $\Pstar=UY$. The consequences follow from Lemma~\ref{lem:pstar}, the invariance of $E$ and of the inner products under $\OO\times\Sym_{13}$, the fact that the symmetry group of $QX$ is $QGQ^{-1}$ when $G$ is that of $X$, and interval evaluation on $\Theta^*$ for~(4).
\end{proof}

The Main Theorem states the value of $\Estar$ in an interval of width $1.02\cdot10^{-25}$; Theorem~\ref{thm:identification} sharpens it to $60$ digits. Both rest on the same global and local arguments; the difference is that the sharper value uses ball arithmetic for transcendental functions, which the formal proof avoids by working with the rational table $p$ and the explicit competitor $W$.

\section{Formal verification in Lean 4}\label{sec:lean}

The Main Theorem is proved in the interactive theorem prover Lean~4~\cite{Lean4} (version~4.36.0), on top of its mathematical library Mathlib~\cite{Mathlib}. The formal proof follows the argument of this paper; every certificate is checked by the Lean kernel itself. This section states the formal theorem and describes how the certificates are checked and what the check costs.

\subsection{The statement}
The statement is a single Lean proposition, \texttt{N13.ThomsonThirteen}, defined in a file of about one hundred lines that imports only Mathlib and the file \texttt{N13/Candidate.lean}, which defines the table $p$ (Table~\ref{tab:table}) and the two energy endpoints. Points are elements of \texttt{EuclideanSpace}~$\R$~(\texttt{Fin 3}), a configuration is a function from \texttt{Fin 13} to points, and the energy \texttt{coulombEnergy} of a configuration $X$ is
\[
 \sum_{i}\sum_{j>i}\|x_i-x_j\|^{-1},
\]
where Lean's convention $0^{-1}=0$ plays no role because competitors are required to have distinct points. In mathematical notation, with $p$ the table, $e_\pm$ the endpoints of the interval in the Main Theorem, $\Conf$ the set of configurations of unit vectors with pairwise distinct points, and $\overline E$ the energy extended by $+\infty$ at collisions, \texttt{ThomsonThirteen} says: there is a configuration $P$ such that
\begin{enumerate}
\item $|P_{ik}-p_{ik}|\le10^{-10}$ for all $i,k$;
\item $e_+-e_-\le10^{-10}$ and $e_-\le E(P)\le e_+$;
\item $P\in\Conf$; $E(P)\le E(X)$ for all $X\in\Conf$; for $X\in\Conf$, $E(X)=E(P)$ if and only if $X$ is in the orbit of $P$; and for every configuration $X$ of unit vectors, $\overline E(P)\le\overline E(X)$, with equality if and only if $X$ is in the orbit of $P$.
\end{enumerate}
Here ``$X$ is in the orbit of $P$'' means that there are a linear isometric equivalence $Q$ of $\R^3$, that is, an element of the full orthogonal group $\OO$ including reflections, and a permutation $\sigma$ of \texttt{Fin 13} with $x_i=Q(p_{\sigma(i)})$ for all $i$. The width bound in item~(2) is part of the statement, so the interval cannot be made vacuous by changing the data. The table and the two endpoints are explicit rational literals. This is exactly the Main Theorem.

The theorem \texttt{N13.Assembly.Live.thomsonThirteen\_live : N13.ThomsonThirteen} has no hypotheses. The command \texttt{\#print axioms} reports that it depends only on \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, the three standard axioms of Lean and Mathlib. A scan of every source file of the proof, comments excluded, finds none of the tokens \texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{unsafe}, \texttt{native\_decide} or \texttt{implemented\_by}, and no external solver or oracle is used.

\subsection{How certificates are checked}
Each certificate is a finite data set, and each kind of certificate has a checker: a function written in Lean that takes the data and returns a Boolean. For each checker a soundness theorem is proved in Lean: if the checker returns \texttt{true} on some data, then the mathematical statement that the data certify holds. The statement that the checker returns \texttt{true} on the actual data is then proved by the tactic \texttt{decide +kernel}, which asks the Lean kernel to evaluate the checker by definitional unfolding. The kernel is the small trusted core of Lean; it does not use compiled code, so its arithmetic on natural numbers and integers (implemented with GMP) is the only trusted arithmetic. All data are integers, and rationals and dyadic numbers are represented by integer numerators over fixed denominators; square roots never occur (Section~\ref{sec:candidate}).

The following kinds of checkers are used.
\begin{itemize}
\item \emph{Positive definiteness.} A symmetric matrix $M$ of order $n$ with integer entries (after clearing a denominator; only its lower triangle is stored) is shown to be positive definite by an integer lower-triangular matrix $L$ and integers $c>0$ and $e\ge0$ such that the residual $R=cM-LL^{\mathsf T}$ has off-diagonal entries at most $e$ in absolute value and diagonal entries at least $(n-1)e$; then $R\succeq0$ by diagonal dominance, and $cM=LL^{\mathsf T}+R\succ0$ when $L$ has non-zero diagonal. The witness is obtained from a floating-point Cholesky factorization by rounding; the check uses only integer multiplication.
\item \emph{Polynomial identities.} The identities of the semidefinite certificates (Theorem~\ref{thm:TT}) are identities between polynomials in three variables with integer coefficients after clearing a common denominator. When all coefficients are below $2^w$ in absolute value and the degrees are at most $D$, such an identity is equivalent to the equality of the two sides at the single point $x=2^{w'}$, $y=x^{D+1}$, $z=y^{D+1}$ for a suitable $w'>w$ (a Kronecker substitution), and the checker evaluates both sides at that point with big-integer arithmetic. The identity of the collar (Certified fact~\ref{cert:collar}), in $26$ variables, is checked coefficient by coefficient over all $27{,}378$ monomials of degree $2$ to $4$.
\item \emph{Sign conditions.} The univariate sign conditions of the three-point bounds are checked in the Bernstein basis on subintervals, with the cubic minorant of Lemma~\ref{lem:cubic} replacing $f$. For $321$ of the $628$ certificates the checker computes the integer Bernstein coefficient lists and tests their signs; for the other $307$ (the occupancy and refinement certificates) it splits the scaled Bernstein polynomial into two polynomials with non-negative integer coefficients, evaluates both at one large integer, and compares the two packed natural numbers digit by digit.
\item \emph{Covers.} The decision trees of the pattern cover (Theorem~\ref{thm:cover}) are stored bit-packed, one natural number per parent pattern, and checked by recursion over the data; the cover is split into $117$ shards with $3{,}223{,}776$ nodes in total. The peel tree of the candidate cell is stored as a prefix tree, and the occupancy trees and the refinement graph as explicit lists.
\item \emph{Reference data.} The facts of Certified fact~\ref{cert:reference}, the frames and coefficient bounds of the collar, and the row sums and coercivity of Section~\ref{sec:local} are rational inequalities and positive-definiteness checks of the kinds above.
\end{itemize}
The analytic parts of the argument (the three-point bound, the cubic minorant, the alignment and registration, the pair expansion and the tail bound of the collar, the criticality of minimizers, the uniqueness estimate, and the assembly of Section~\ref{sec:reduction}) are proved in Lean directly, as general theorems over $\R$ about the real energy function, from Mathlib's real analysis and linear algebra.

\subsection{Cost}
The formal proof consists of $1{,}085$ Lean modules. Of these, $628$ are generated modules, one per semidefinite certificate, which contain the packed data and the kernel checks; together they occupy $4.6$~GB and account for most of the checking time. The remaining $457$ modules, about $56{,}000$ lines and $35$~MB including data, contain the definitions, the checkers and their soundness proofs, the analytic arguments, the other certificates and the assembly.

Built from the archive on a computing cluster, all $1{,}085$ modules compile with exit code $0$ in about $60$ hours of single-core time (the sum over modules of the processor time). The slowest single module, the degree-$12$ certificate of $X_{29}$, takes about $17$ minutes, and the peak memory of a module is about $30$~GB. The collar certificate takes about $5$ minutes of kernel time for the polynomial identity, $1$ minute for the positive-definiteness check of the Gram matrix of order $377$, and about $3$ minutes for the comparison of the pair polynomials with the certified polynomial. The modules are largely independent and can be compiled in parallel; the generated modules are packed so that a single Lean process stays within the operating system's limit on memory-mapped files.

\subsection{Reproduction}
The archive~\cite{XieN13data} (\href{https://doi.org/\zenodoDOI}{\texttt{doi:\zenodoDOI}}) contains the Lean sources, the certificate data and the scripts that generate the packed modules from the data. It fixes the Lean toolchain (\texttt{leanprover/lean4:v4.36.0}) and the Mathlib revision. The statement file \texttt{N13/Statement.lean} and the data file \texttt{N13/Candidate.lean} that it imports are fixed; their SHA-256 hashes are
\begin{center}
\texttt{3a04a44c2766c75cffee4a1643c95b4c96ec76763e4ee43eb8fe88a371b4e485},\\
\texttt{c3c6d71c3b9754bdc3a10c52f34d15ed994c165d23dbbd3685185f5c4c322a0a}.
\end{center}
The generated modules are not trusted: they are inputs to the kernel check, and a wrong or altered module fails to compile or does not prove the statement. The archive also contains the build scripts, the build logs, the output of \texttt{\#print axioms} and the forbidden-token scan.

\section{Concluding remarks}\label{sec:limitations}

The proof is computer-assisted, and it is formally verified: every certificate is checked by the Lean kernel through a checker whose soundness is proved in Lean, and the Main Theorem is a Lean theorem that depends only on the standard axioms (Section~\ref{sec:lean}). The certificates were found by floating-point computation and were also verified by independent checkers in exact rational arithmetic (Appendix~\ref{sec:verification}). Section~\ref{sec:identification} is the only part of the paper that relies on Arb ball arithmetic~\cite{Johansson2017} outside the formal proof; the Main Theorem does not use it.

The margins of the proof are small but strictly positive. The smallest exclusion margin is $B-\Ecap>5.498\cdot10^{-5}$, on a shell piece of the candidate cell (Section~\ref{sec:candcell}); among the non-candidate cells the smallest is $B-\Ecap>1.828\cdot10^{-4}$ (Certified fact~\ref{cert:cells}), and among the occupancy obligations $B-\Ecap>2.16\cdot10^{-4}$ (Table~\ref{tab:patterns}). On the recognition piece $0<\Ecap-B\le5.253\cdot10^{-6}$, which gives the Gram radius $\delta_A<0.041843$. In the radial collar, the certified quadratic coefficient exceeds the required $m=1/256$ by a relative margin of about $2\%$ ($\mu'-(m+D)(1+\theta_G)>8.8\cdot10^{-5}$), and the uniqueness estimate~\eqref{eq:propU} has bracket greater than $0.0152$. Every exclusion is proved against the exact value $\Ecap$, which exceeds $\Estar$ by less than $6.7\cdot10^{-13}$.

The method (contact patterns, a cover tree, three-point bounds adapted to cells, a penalty bound for recognition, a radial sum-of-squares collar and a uniqueness estimate near a critical point) is not specific to thirteen points; the threshold $\theta=1/10$, the forbidden patterns, the peel tree and the radii were chosen for this problem. All certificates were designed with formal checking in mind: integer data, comparisons of squares instead of square roots, low degrees, and positive-definiteness witnesses checked by integer arithmetic. This kept the cost of the formal proof at about $58$ single-core hours.

\section*{Data availability}\label{sec:data}
The Lean~4 sources of the formal proof, the certificate data in the form read by the Lean checkers, the external checkers and the complete certificate archive (the $628$ semidefinite certificates, the separation certificate, the cover tree, the split trees of the exclusions and of the candidate cell, the reference data and the certificate of the local estimate) are contained in the archive~\cite{XieN13data}, \href{https://doi.org/\zenodoDOI}{\texttt{https://doi.org/\zenodoDOI}}. Section~\ref{sec:lean} and Appendix~\ref{sec:verification} describe how the proof is checked.

\subsection*{Use of AI tools}
Claude and Codex were used to assist with editing the paper, checking mathematical proofs, writing verification code, and the Lean formalization.

\appendix
\section{Constants}\label{app:constants}

\begin{table}[ht]
\centering
\caption{Constants of the proof. Decimal values of lower bounds are truncated and of upper bounds rounded up; the proof uses only the exact values.}\label{tab:constants}
{\small
\begin{tabular}{@{}lll@{}}
\toprule
symbol & exact value & meaning\\
\midrule
$\Ecap$ & $32354905694875/2^{39}$ & energy cap, $\Ecap-\Estar<6.7\cdot10^{-13}$\\
$\theta$ & $1/10$ & contact threshold\\
$\tone$ & $25/32$ & separation bound (Lemma~\ref{lem:sep})\\
$E_{\mathrm{sep}}$ & $588532307/10^7$ & separation energy\\
$t_2$ & $524213/2^{19}$ & cut of the separation certificate\\
$B_{\mathrm{LP}}$ & $4134682856450575/2^{46}$ & Legendre bound, $\approx58.75737$\\
$\eta_\tau$ & $10^{-16}$ & Gram error of $\tau$ (Certified fact~\ref{cert:reference})\\
$a$, $b$ & $418425177/10^{10}$, $49/10^9$ & recognition radius, centre error\\
$\delta_A$ & $a+b=0.0418425667$ & Gram radius of Proposition~\ref{prop:A}\\
$\delta$, $c$, $s_0$ & $41843/10^6$, $71/100$, $17/4$ & registration (Lemma~\ref{lem:R1})\\
$r_R$ & $41/2000$ & registration and collar radius\\
$m$, $g$ & $1/256$, $10^{-14}$ & radial collar (Theorem~\ref{thm:collar})\\
$\theta_G$, $\rho$ & $2^{-40}$, $21/1024$ & frame tolerance, coordinate scale\\
$K_{\mathrm{row}}$ & $83$ & tail row-sum bound of the collar\\
$\mu'$ & $2714755865876689\cdot2^{-59}$ & quadratic coefficient of the collar\\
$\hat d$ & $179\cdot2^{-62}$ & rounding shift of the collar\\
$D$ & $83r_R^3+27378\cdot2^{-64}$ & quadratic loss of the collar\\
$G_1$ & $6\cdot2^{-57}+5148\cdot2^{-120}$ & linear loss of the collar\\
$k_0$, $K_\pi$ & $1/64$, $2^{14}$ & coercivity (Lemma~\ref{lem:coercive})\\
$s_2$, $\lambda$ & $1415/1000$, $1416/1000$ & uniqueness estimate~\eqref{eq:propU}\\
$C_1$, $B$, $C$ & $220$, $10$, $18$ & row-sum bounds in~\eqref{eq:propU}\\
$a_U$ & $10^{-6}$ & radius of Proposition~\ref{prop:C}\\
\bottomrule
\end{tabular}
}
\end{table}

\section{The forbidden patterns}\label{app:patterns}
Table~\ref{tab:patterns} lists the $30$ forbidden patterns of the cover tree, ordered by the number of vertices and of edges. The names $X_1,\dots,X_{30}$ are used in this paper; the archive names identify the files in the certificate archive~\cite{XieN13data}. Section~\ref{sec:exclusions} gives the proofs.

\begin{table}[p]
\centering
\caption{The $30$ forbidden patterns. Vertices are $0,\dots,k-1$; an edge $ab$ is written $ab$. The identifier names the pattern in the certificate archive and in the Lean sources~\cite{XieN13data}. The margin is the smallest $B-\Ecap$ over the certificates of the pattern (truncated).}\label{tab:patterns}
\footnotesize
\begin{tabular}{@{}lllp{6.2cm}lll@{}}
\toprule name & identifier & $k$ & edges & method & $D$ & margin\\ \midrule
$X_{1}$ & \texttt{x088\_k5} & 5 & (none) & refinement (45 cert.) & 8--10 & $1.11\cdot10^{-3}$\\
$X_{2}$ & \texttt{x225\_k5} & 5 & 04 14 24 34 & single & 8 & $1.81\cdot10^{-2}$\\
$X_{3}$ & \texttt{x142\_k5} & 5 & 04 14 23 24 34 & split (57 cert.) & 6--10 & $2.16\cdot10^{-4}$\\
$X_{4}$ & \texttt{x238\_k5} & 5 & 03 04 13 14 23 24 & single & 8 & $1.14$\\
$X_{5}$ & \texttt{x177\_k5} & 5 & 03 04 13 14 23 24 34 & single & 12 & $1.13\cdot10^{-2}$\\
$X_{6}$ & \texttt{x226\_k5} & 5 & 01 02 03 04 12 13 14 23 24 34 & single & 8 & $1.07\cdot10^{-1}$\\
$X_{7}$ & \texttt{x155\_k6} & 6 & 25 34 & split (18 cert.) & 6--10 & $8.52\cdot10^{-3}$\\
$X_{8}$ & \texttt{x093\_k6} & 6 & 05 15 24 34 45 & split (18 cert.) & 8--10 & $5.35\cdot10^{-3}$\\
$X_{9}$ & \texttt{x112\_k6} & 6 & 23 24 25 34 35 45 & split (23 cert.) & 6--10 & $1.11\cdot10^{-3}$\\
$X_{10}$ & \texttt{x157\_k6} & 6 & 04 05 14 15 23 25 34 & split (24 cert.) & 8--10 & $3.56\cdot10^{-3}$\\
$X_{11}$ & \texttt{x217\_k6} & 6 & 04 05 14 15 23 25 34 45 & single & 10 & $1.97\cdot10^{-2}$\\
$X_{12}$ & \texttt{x141\_k6} & 6 & 01 05 15 23 24 25 34 35 45 & split (28 cert.) & 6--10 & $2.29\cdot10^{-3}$\\
$X_{13}$ & \texttt{x215\_k6} & 6 & 05 13 14 15 23 24 25 35 45 & single & 8 & $4.45\cdot10^{-2}$\\
$X_{14}$ & \texttt{x233\_k6} & 6 & 03 04 05 12 14 15 23 25 34 & single & 10 & $2.66\cdot10^{-2}$\\
$X_{15}$ & \texttt{x143\_k6} & 6 & 05 13 14 15 23 24 25 34 35 45 & single & 10 & $3.66\cdot10^{-3}$\\
$X_{16}$ & \texttt{x189\_k6} & 6 & 03 04 05 12 14 15 23 25 34 45 & single & 10 & $2.55\cdot10^{-2}$\\
$X_{17}$ & \texttt{x223\_k6} & 6 & 03 04 05 12 14 15 24 25 34 35 & single & 8 & $6.00\cdot10^{-2}$\\
$X_{18}$ & \texttt{x180\_k6} & 6 & 03 04 05 12 14 15 23 24 25 34 35 & single & 8 & $1.29\cdot10^{-2}$\\
$X_{19}$ & \texttt{x220\_k6} & 6 & 01 04 05 12 13 23 24 25 34 35 45 & single & 8 & $4.91\cdot10^{-2}$\\
$X_{20}$ & \texttt{x236\_k6} & 6 & 04 05 12 13 14 15 23 24 25 34 35 & single & 8 & $1.64\cdot10^{-1}$\\
$X_{21}$ & \texttt{x219\_k6} & 6 & 03 04 05 12 13 14 15 23 24 25 35 45 & single & 8 & $5.27\cdot10^{-2}$\\
$X_{22}$ & \texttt{x235\_k6} & 6 & 02 03 04 05 12 13 14 15 24 25 34 35 & single & 8 & $3.33\cdot10^{-1}$\\
$X_{23}$ & \texttt{x221\_k6} & 6 & 02 03 04 05 12 13 14 15 24 25 34 35 45 & single & 8 & $9.92\cdot10^{-2}$\\
$X_{24}$ & \texttt{x136\_k7} & 7 & 15 16 23 24 34 56 & split (7 cert.) & 8--10 & $1.58\cdot10^{-3}$\\
$X_{25}$ & \texttt{x010\_k7} & 7 & 14 25 26 35 36 46 56 & split (72 cert.) & 6--10 & $2.48\cdot10^{-4}$\\
$X_{26}$ & \texttt{x178\_k7} & 7 & 05 06 14 16 23 25 34 35 36 45 46 & single & 10 & $2.14\cdot10^{-2}$\\
$X_{27}$ & \texttt{x000\_k7} & 7 & 05 06 14 16 24 25 34 35 36 45 46 56 & single & 8 & $8.23\cdot10^{-3}$\\
$X_{28}$ & \texttt{x027\_k7} & 7 & 01 02 15 16 23 24 34 35 36 45 46 56 & split (15 cert.) & 6--10 & $1.69\cdot10^{-3}$\\
$X_{29}$ & \texttt{x109\_k7} & 7 & 04 05 06 12 13 16 23 25 26 34 36 45 46 56 & single & 12 & $2.94\cdot10^{-3}$\\
$X_{30}$ & \texttt{x211\_k7} & 7 & 03 04 05 06 12 14 15 16 23 25 26 35 36 45 46 56 & single & 8 & $8.48\cdot10^{-2}$\\
\bottomrule
\end{tabular}
\end{table}

\clearpage

\section{Certificate statistics}\label{app:stats}

\begin{table}[ht]
\centering
\caption{The semidefinite certificates. Sizes are of the source JSON files of the certificate archive.}\label{tab:stats}
{\small
\begin{tabular}{@{}lrrl@{}}
\toprule
group & number & size & degrees\\
\midrule
single exclusions (Section~\ref{sec:single}) & $20$ & $0.17$~GB & $8^{13}$, $10^{5}$, $12^{2}$\\
occupancy obligations (Section~\ref{sec:occupancy}) & $262$ & $3.59$~GB & $6^{24}$, $8^{193}$, $10^{45}$\\
refinement graph (Section~\ref{sec:refine}) & $45$ & $0.68$~GB & $8^{23}$, $10^{22}$\\
far cells (Cert.~fact~\ref{cert:cells}(2)) & $182$ & $1.58$~GB & $6^{182}$\\
near and candidate cells (Cert.~facts~\ref{cert:cells}(1), \ref{cert:candidate}) & $119$ & $1.35$~GB & $6^{108}$, $8^{11}$\\
\midrule
total & $628$ & $7.38$~GB & $6^{314}$, $8^{240}$, $10^{72}$, $12^{2}$\\
\bottomrule
\end{tabular}
}
\end{table}

Exponents give the number of certificates of each degree. In addition, the proof uses one Legendre certificate of degree $16$ (Lemma~\ref{lem:sep}), the cover tree, the reference data (Certified fact~\ref{cert:reference}), the collar certificate (Certified fact~\ref{cert:collar}) and the coercivity certificate (Lemma~\ref{lem:coercive}).

\emph{Cover tree.} Level sizes $1,1,2,4,11,28,89,297,991,2754,5200,4837,1767,191$; $2.418\cdot10^7$ pairs $(g,S)$; $3{,}223{,}776$ decision-tree nodes in $15{,}982$ decision trees.

\emph{Occupancy trees.} Per pattern, between $1$ and $6$ splits, $7$ to $150$ leaves and $7$ to $72$ obligations.

\emph{Candidate cell.} $150$ slabs; $11{,}365$ energy pieces and $1$ recognition piece; $110$ distinct certificates for the energy pieces ($108$ of degree $6$, $2$ of degree $8$), each used with up to four distinct label permutations, possibly on pieces from many slabs; the recognition certificate has degree $8$.

\emph{Collar.} Pair polynomial with $2{,}923$ terms; Gram matrices of orders $377$ and $26$; $27{,}378$ coefficients checked in the identity.

\section{Verification methods}\label{sec:verification}
The proof is checked in two independent ways.

\emph{Lean.} The formal proof (Section~\ref{sec:lean}) checks every certificate in the Lean kernel through checkers whose soundness is proved in Lean, and proves the Main Theorem from them; this is the primary verification.

\emph{Python.} Most certified facts were also checked by checker programs written in Python, independently of the Lean checkers. Exact arithmetic uses \texttt{python-flint} (\texttt{fmpq}, \texttt{fmpq\_mat}, \texttt{fmpq\_mpoly}) and Python's \texttt{fractions}; interval arithmetic uses Arb~\cite{Johansson2017} through \texttt{python-flint}. Each program rejects any input that it cannot verify. The checkers verify the separation bound (Lemma~\ref{lem:sep}), the cover tree (Certified fact~\ref{cert:cover}), the typed certificates (Section~\ref{sec:typedcheck}), the occupancy trees (Section~\ref{sec:occupancy}), the refinement graph (Section~\ref{sec:refine}), the cells and the candidate cell (Section~\ref{sec:cells}), the collar certificate (Section~\ref{sec:collar}), the bound $|q-p|\le2^{-40}$ and the energy enclosure of $q$ in Certified fact~\ref{cert:reference}, and items (1), (3) and (4) of Lemma~\ref{lem:pstar}. The remaining facts are checked only in Lean: the other items of Certified fact~\ref{cert:reference}, the registration bound, and the uniqueness argument of Section~\ref{sec:local}. Each checker was reviewed by a reader other than its author, with the aim of finding invalid certificates that it accepts.

The Lean sources, the Python checkers and the certificate data form the archive~\cite{XieN13data}. Its documentation maps each certified fact of this paper to its checkers and to the commands that reproduce them, and a SHA-256 manifest pins every file. Running all Python checkers takes about $9$ hours of single-core time.


\end{document}